\documentclass[12pt,a4paper]{article}
\usepackage[margin=30mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,enumitem,booktabs,array,tabularx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{22,53,88}
\definecolor{sea}{RGB}{0,96,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand\ZZ{\mathbb Z}
\newcommand\OO{\mathcal O}
\newcommand\Aff{\mathbb A}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Proj}{Proj}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\title{Socle Degree Four Is the Sharp Threshold\\ for Murphy's Law at Gorenstein Points\\ of Hilbert Schemes}
\author{David Ganz}
\date{December 2026}
\hypersetup{pdfauthor={David Ganz},pdftitle={Socle Degree Four Is the Sharp Threshold for Murphy's Law at Gorenstein Points of Hilbert Schemes},pdfdisplaydoctitle=true}
\begin{document}
\maketitle
\begin{abstract}
Every singularity type of finite type over the integers occurs, up to smooth equivalence, on a full Hilbert scheme of points of affine space at a standard graded local Gorenstein algebra of socle degree four. Four is minimal. Every embedded local Gorenstein algebra of socle degree at most three at a positive-characteristic Hilbert point lifts over an unramified discrete valuation ring of mixed characteristic, even for inseparable support. The quartic construction also realizes every type on an exact-rank scheme of middle catalecticants, with its minor equations. We couple multiplication on a surface to a six-dimensional symmetric trilinear form and prove an ordered tensor identity by an integer certificate valid in all characteristics. The square of the apolar ideal detects all negative tangents. A normalized socle functional gives an explicit \'etale model over a projective rank chart. For each type we obtain infinitely many nonisomorphic algebras sharing one associated graded algebra. Length and ambient dimension vary, and their ratio can tend to $26/5$ for each prescribed type.
\end{abstract}
\clearpage
\tableofcontents

\section{How short can a universal algebra be?}

Fix a point of a scheme of finite type over the integers. It could be the crossing of two branches, a point with a prescribed order of nilpotence, or a point whose deformations stop at a particular power of a prime. How little multiplication is needed in a finite algebra for its embedded deformations to reproduce this local geometry?

In a local Gorenstein algebra with maximal ideal $\mathfrak m$, the last nonzero power of $\mathfrak m$ is a line over the residue field. If it is the third power, then after a choice of coefficient field the essential data consist of a symmetric trilinear array and a bilinear correction. Their entries can be lifted independently. With one more power, products of pairs acquire a pairing with each other. Its rank couples different entries of the multiplication table. We show that these constraints can carry the full deformation theory of a projective surface, even when every embedded direction in the surrounding Hilbert scheme is allowed.

\subsection{The threshold}

We use the equivalence relation on pointed schemes generated by smooth morphisms taking the specified point to the specified point \cite{vakil,lee}. Maps and schemes are over $\ZZ$ unless another base is specified. Points need not be closed. A \emph{type} is an equivalence class for this relation. We consider types with a representative of finite type over $\ZZ$. Residue fields can change in a comparison. This convention keeps the structure map to $\Spec\ZZ$, which detects phenomena invisible over a fixed field.

Write $\mathcal H_{N,\ell}=\Hilb^\ell(\Aff^N_{\ZZ}/\ZZ)$. At a point with residue field $\kappa$ the universal quotient gives a finite $\kappa$-algebra $A$. For $A$ local, its socle is $0:_A\mathfrak m$ and its socle degree is $\max\{i:\mathfrak m^i\ne 0\}$. The Gorenstein condition says that the socle has dimension one over $A/\mathfrak m$. We call a graded algebra standard if it has degree-zero part $\kappa$ and is generated in degree one.

\begin{theorem}[Sharp threshold]\label{th:main}
Every type occurs on some $\mathcal H_{N,\ell}$ at a homogeneous ideal defining a standard graded local Gorenstein quotient with Hilbert function
\[
                    (1,N,b,N,1).
\]
For each type one can take $N$ arbitrarily large with $b/N$ tending to $16/5$. The quotient has embedding dimension $N$.

Even allowing arbitrary embeddings and dropping the grading, the local Gorenstein quotients with $\mathfrak m^4=0$ do not realize every type. In each residue characteristic $p$ they miss the type of $\Spec\mathbb F_p$. In characteristic zero they miss the type of $\Spec\ZZ[t]/(t^2)$ at $(t)$.
\end{theorem}

The conclusion concerns the ambient scheme at the specified point. For example, at a point supported at zero, nearby embedded deformations are allowed to move the support, acquire more than one support point, or change the Hilbert function. Part of the proof explains why, for the points constructed here, the latter two possibilities are locally excluded on geometric fibers.

\subsection{A second realization with one matrix}

For a free module $E$ of rank $N$ take a linear functional $F$ on $\Sym^4 E$. Define its middle catalecticant by
\[
        B_F(u,v)=F(uv),\qquad u,v\in\Sym^2 E .
\]
Let $\mathcal C_{N,b}$ be the locally closed scheme in the affine space of such functionals where the $(b+1)$-minors of $B_F$ vanish and the $b$-minors generate the unit ideal. In monomial bases the entries identified with one another are exactly those indexed by equal products. There are no binomial coefficients. The word \emph{concise} means that contraction in one slot has zero kernel over the field in question.

\begin{theorem}[Quartic rank schemes]\label{th:cat}
Every type occurs on some $\mathcal C_{N,b}$ at a concise functional. At the constructed point its apolar quotient gives the Hilbert point of Theorem~\ref{th:main}. The comparison between the two schemes holds with their given equations.
\end{theorem}

The rank is prescribed by the surface construction. There is no assertion about an arbitrary pair $(N,b)$, or about the rank of a sum of fourth powers. For instance, in characteristic two the ordinary evaluation $F(v,v,v,v)$ can discard all the entries we need. A symmetric four-linear form and a functional on $\Sym^4 E$ are two interchangeable descriptions throughout.

\subsection{Where the extra degree enters}

Take a surface with the desired deformation space. Embed it so positively that its quadrics and the relations of degree three among them determine its local Hilbert scheme. Let $V$ be the linear sections, $R$ the homogeneous coordinate ring, and $D$ a space of dimension six. Our functional has a sparse description on
\[
                 E=(V\otimes D)\oplus R_3^* .
\]
Only triples from the first summand paired with a single argument from the second contribute. On these arguments the value is
\[
 F(a\otimes i,b\otimes j,c\otimes k,y)=C(i,j,k)y(abc).
\]
Here $C$ is a scalar trilinear form. Its six coordinates in each slot separate identities which would coincide if we used surface multiplication alone.

Two issues arise immediately. A deformation of a matrix of pairings need not preserve this product formula. A deformation of the apolar quotient need not be homogeneous. For the first issue we prove an identity for \emph{ordered} four-tensors. With the sections $a,b,c,d$ fixed, interchanging their colors alone need not preserve the value of a perturbation. An identity for symmetric tensors alone would leave a gap. For the second issue we compute the high degrees of the quotient by the square of the apolar ideal. They force every negative-degree change to be a translation. After translation, lower terms of a dual generator remain. They are unrestricted because the only residual rank test is the middle pairing of the leading quartic.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[node distance=7mm,>=Stealth,
 box/.style={draw=ink,rounded corners,fill=ink!3,align=center,text width=52mm,minimum height=13mm,font=\small},
 arr/.style={->,thick,draw=sea}]
\node[box] (a) {Surface in a high\\complete embedding};
\node[box,right=12mm of a] (b) {Quadrics and cubics\\with $VU\subset H$};
\node[box,below=of b] (c) {Rank of the map\\on two colored inputs};
\node[box,below=of c] (d) {Middle catalecticant\\of a quartic};
\node[box,left=12mm of d] (e) {Filtered quotients\\with a perfect functional};
\node[box,above=of e] (f) {Full Hilbert scheme\\at the apolar point};
\draw[arr] (a)--(b);\draw[arr] (b)--(c);\draw[arr] (c)--(d);
\draw[arr] (d)--(e);\draw[arr] (e)--(f);
\end{tikzpicture}
\caption{Order of the local comparisons. Each arrow stands for a proof of equality of types and can involve smooth maps in both directions. The last arrow uses the degree-five and degree-six calculations.}
\end{figure}

\subsection{Relation to earlier results}

Vakil's realization of singularities on moduli of surfaces \cite{vakil}, with the incidence theorem of Lee and Vakil \cite{lee}, provides the input. Erman \cite[Question 1.1 and Theorem 1.2]{erman} asked for the full Hilbert scheme of points and proved realization on Hilbert function strata. His use of embedded surfaces is central here. Related restrictions on the deformation problem include the fixed loci on Quot schemes studied by Schmiermann \cite{sch}. Jelisiejew \cite{path} realized types up to retraction in bounded ambient dimension and obtained strong consequences for lifting. Smooth equivalence retains more information. For example the augmentation of $\kappa[t]/(t^2)$ to $\kappa$ splits, while the two local schemes differ in reducedness. Our ambient dimension grows.

The closest predecessor is the socle-degree-five construction \cite{five}. That paper gives full smooth equivalence at Gorenstein points and asks whether socle degree four suffices. We retain the surface and the separation of translation directions. In degree five the complementary degrees can be arranged in two lists of equal length. In degree four the middle degree pairs with itself, and the equations for this block must be controlled under deformations in every bidegree. The ordered identity, the quartic calculation and the short-algebra lifting argument address the threshold question. All comparisons used below are proved independently of the degree-five theorem.

The study of elementary components supplies a second line of precedent. Jelisiejew's theory of trivial negative tangents \cite{elem} explains when local support persists up to translation. Squares of apolar ideals occur in the study of length fourteen \cite{vsp} and of general cubics \cite{ltSz}. For a systematic study in odd degrees see \cite{odd}. Our calculation is for a special family of quartics and must work at singular points in mixed characteristic. The weight argument below takes place in a ring of multiplication tables. It requires no assumption of generic smoothness. For other constructions of nonreduced components see \cite{four}. The inverse systems viewpoint is related to the classification of local Gorenstein algebras in \cite{localAG,ltER,er4}. Free parameters in a family of dual generators need not be removable by an isomorphism of algebras.

Questions about minors as scheme equations also occur in the study of cactus schemes \cite{bk}. Here we use the rank equations themselves as a parameter space for singularities. We make no identification of the resulting scheme with a cactus or secant variety.

\subsection{Dependence of the conclusions}

The surface input and a linear presentation theorem for Veronese rings are used only for realization. The lower bound in mixed characteristic uses elementary multiplication tables and field lifting. In particular, the sharp threshold over $\ZZ$ is independent of the results about general cubics used for the characteristic-zero strengthening. Readers interested in this direction can go directly to Theorem~\ref{lt:lift}. The integer calculation in Section~\ref{ct:section} concerns a fixed six-dimensional space. Its size is independent of the singularity type.

\section{Comparing schemes by local equations}\label{sec:pivots}

All rank conditions in this proof are imposed by minors. Taking a reduced locus or working only with tangent spaces could change the type we want to realize.

\begin{lemma}[Pivot calculation]\label{lem:pivot}
On the open where an $h$ by $h$ submatrix $A$ of a matrix $L$ is invertible, rearrange rows and columns so that
\[
            L=\begin{pmatrix}A&B\\ C&D\end{pmatrix}.
\]
The ideal of $(h+1)$-minors is the ideal of entries of
$D-CA^{-1}B$. On its zero scheme the image and kernel of $L$ are direct summands whose formation commutes with arbitrary base change. The projection $Q$ to the second target summand along the pivot columns satisfies $QL=0$ there. At a field point of rank $h$, the differential of the residual matrix in direction $\dot L$ is the map from the kernel to the cokernel induced by $\dot L$.
\end{lemma}
\begin{proof}
Subtract $CA^{-1}$ times the top rows from the bottom rows, and then clear the upper right block by column operations. These operations are invertible over the localized coordinate ring, so preserve every determinantal ideal. With the pivot changed to the identity, every residual entry is a minor and every larger minor uses such an entry. This proves the assertion about ideals and the splitting. Explicitly $Q(u,v)=v-CA^{-1}u$. Write the residual block as $QLP$ where $P$ sends $w$ to $(-A^{-1}Bw,w)$. At the point, $LP=0$ and $QL=0$, so differentiation leaves $Q\dot L P$.
\end{proof}

For a symmetric pairing one can take a basis for the quotient by its radical from the original list and use the same pivot indices on both sides. The differential is then restriction to the radical in both arguments, even for an alternating symmetric pairing in characteristic two.

\begin{lemma}[Eliminating coordinates]\label{lem:cut}
Suppose $z_1,\ldots,z_e$ are coordinates in an open part of an affine space over a base, vanishing at the specified point. Let $f_\nu$ be equations belonging to $(z_1,\ldots,z_e)$. If their partial derivatives in the $z$ coordinates have column rank $e$ over the residue field, the $f_\nu$ generate $(z_1,\ldots,z_e)$ locally. Further equations can then be evaluated with $z=0$.
\end{lemma}
\begin{proof}
Write $f_\nu=\sum a_{\nu j}z_j$. The coefficient matrix reduces to the indicated Jacobian, hence has a left inverse after localizing at a minor. The same identity persists in any further quotient.
\end{proof}

The equations used for elimination must vanish identically along the whole coordinate subspace before other equations are imposed. For example $z-x^2$ has a unit $z$ derivative at zero. In the presence of $xz=0$ the actual residual equation is $x^3=0$. Setting $z=0$ at the outset would produce $x^2=0$.

\subsection{Choice of coordinates over the integers}

For a differential we may freely choose bases over the residue field. For an actual change of parameters we need a morphism in a neighborhood over $\ZZ$. Given independent tangent columns from a family of maps written in fixed coordinates, we complete the columns by a subset of the standard basis. The corresponding complement is then defined over $\ZZ$. Similarly a normalization by a nonvanishing coordinate is defined on a principal open. The Jacobian criterion applied to a map between open parts of affine spaces of equal relative dimension gives an \'etale morphism where its determinant is invertible \cite{stacks}. Pulling back a closed scheme along this map compares the local schemes even when they are singular. This requires no lift of the distinguished point to characteristic zero.

In a diagram with $\kappa$-valued points we use their images as scheme points. A frame may have coordinates generating a larger field than those of the underlying subspace. The frame map is still smooth at that point. Fiber calculations alone are used below for rank and differential tests. Smoothness of a fiber by itself would give no relative comparison, as the fiber over $p$ of $\Spec\ZZ/(p^2)$ illustrates.

\section{A surface encoded in two consecutive degrees}\label{source:section}

Fix the singularity type to be realized. We first represent it by
a closed incidence in a product of two Grassmannians. The equations
say that multiplication by a variable carries the first subspace
into the second. A linear presentation of the ideal makes this
short record sufficient even for infinitesimal deformations.

\subsection{An embedded surface of the prescribed type}

We use the surface construction in Vakil's Murphy's law theorem
\cite[Theorem 1.1, M2, and Theorems 4.4--4.5]{vakil}, with
the incidence theorem over the integers of Lee and Vakil
\cite{lee}. The input is a smooth geometrically connected
projective surface $X$ with ample canonical bundle, with
\[
 H^1(X,\OO_X)=0,
\]
and with the prescribed singularity type in the moduli problem
of smooth canonically polarized surfaces. This vanishing is part
of the construction, specifically \cite[Theorem 4.5(a)]{vakil}.
We use the surface as a source of embedded deformations, as in
\cite[proof of Theorem 1.2]{erman}. The arithmetic base matters
here. Restricting all deformation problems to the residue field
would lose the information about which integers vanish on
infinitesimal neighborhoods.

In a smooth proper family the relative canonical bundle commutes
with base change. Choose $n$ sufficiently large that $L=\omega_X^n$
gives a complete embedding and has vanishing higher cohomology.
For each such $n$, the map from the embedded Hilbert scheme to
the surface moduli stack forgetting the embedding is smooth at
this point. It is defined on the open locus of smooth geometrically
connected surfaces with ample canonical bundle. We explain the
lifting argument since we will change the embedding repeatedly.

Consider a small extension $A'\to A$ of local Artinian test rings
with kernel $E$ killed by the maximal ideal of $A'$. We are given
a surface over $A'$ and an embedding of its restriction over $A$,
with the identification of the underlying family. Write $X_0$
for the residue surface, allowing field extension. Two lifts of
an invertible sheaf across this extension are isomorphic if both
exist. Indeed the kernel sheaf in the reduction of units is
additively $E\otimes\OO_{X_0}$ by flatness and $E^2=0$, and its
first cohomology vanishes. The same exact sequence gives lifting of
global units, so a chosen identification on the restriction can also
be respected. Applying this argument successively from the residue
field to $A$ identifies the embedded hyperplane bundle over $A$
with the $n$th canonical power, which already has a lift over $A'$.

The embedding over $A$ supplies the coordinate sections of that
line bundle. They form a basis by completeness on the special
fiber and cohomology and base change. They lift to a basis over
$A'$ by the vanishing of $H^1(X_0,L_0)$, where $L_0$ is the
corresponding canonical power. The lifted sections generate by
Nakayama's lemma. Their morphism to projective space is a closed
immersion. Indeed it is proper and quasi-finite, hence finite,
and surjectivity of the map of structure sheaves follows by
reduction and Nakayama's lemma. This gives the required lifting
even when the small extension changes the characteristic.

One can carry this out after base change to a smooth atlas of the
stack. The map is locally of finite presentation, and the
small-extension criterion gives smoothness at the chosen point.
In the fiber product with an atlas choose a common point recording
the identification of the abstract and embedded surfaces. Taking a
scheme chart there gives smooth pointed maps to the atlas and to
the embedded Hilbert scheme. Thus we have a comparison by smooth
maps of schemes. We use standard results on cohomology and base
change, smoothness and flatness as in \cite{hart,stacks}.

\subsection{Choosing the presentation}

Choose a fixed sufficiently high very ample canonical power
$L_*$ giving a projectively normal embedding. For existence,
start with any very ample power and take a sufficiently high
Veronese. Polynomial restrictions onto the sections of the
original twists are surjective in every sufficiently large
degree by Serre vanishing for the ideal sheaf. Every monomial
in a multiple of the new degree is a product of monomials of that
degree, so the new complete system generates the section ring.
Normality follows from normality of the smooth surface and the
full section ring description. Smoothness and geometric
connectedness here imply geometric integrality.

Now take $\OO_X(1)=L_*^c$ for arbitrarily large $c$, and write
\[
 V=H^0(X,\OO_X(1)),\qquad m=\dim V,\qquad S=\Sym V,
 \qquad R=S/I .
\]
Here $I$ is the saturated homogeneous ideal in the complete
embedding in $\mathbb P(V^*)$. Then $R$ is a domain and
$R_j=H^0(X,\OO_X(j))$ for every $j\ge0$. The coordinate ring is
the $c$th Veronese of the fixed standard graded section ring.
By Bruns, Conca and R\"omer \cite[Corollary 5.3(a)]{bcr}, once $c$
is at least the slope of that ring over its polynomial presentation,
the Veronese has index at least $c$. The slope is finite by the
finite graded free resolution over a polynomial ring. We use just
index at least two, which works in every characteristic. Thus $I$
is generated by quadrics and its first syzygies are generated by
linear relations among those quadrics. In addition take $c$ large
enough that all higher cohomology of $\OO_X(j)$ vanishes for
$j\ge1$. The smooth comparison applies for all these choices.

Use
\[
 U=I_2,\qquad H=I_3,\qquad
 \mathcal K=\ker(V\otimes U\longrightarrow H).
\]
Here $\mathcal K$ is the space of linear syzygies.
In particular $H=VU$, and for $j\ge3$ the complex
\begin{equation}\label{source:linear}
 S_{j-3}\otimes\mathcal K\longrightarrow S_{j-2}\otimes U
         \longrightarrow S_j
\end{equation}
is exact at the middle term. The first arrow multiplies the
linear coefficients of the relations by forms of degree $j-3$.

\subsection{Recovering all higher degrees}

Give $V$ a basis and use the corresponding free coordinates over
$\ZZ$. Consider the incidence scheme $\mathcal I$ parametrizing
subbundles with locally free quotients
\begin{equation}\label{source:pairs}
 U'\subset S_2,\qquad H'\subset S_3,\qquad VU'\subset H',
\end{equation}
with the ranks of $U,H$. We suppress extension of the free modules
to the test base. The last condition is the zero scheme of the
map $V\otimes U'\to S_3/H'$ on the product of Grassmannians.

\begin{proposition}\label{source:inc}
The incidence scheme \eqref{source:pairs} near $(U,H)$ is isomorphic
to the embedded Hilbert scheme near $[X]$. In particular its
point has the prescribed singularity type.
\end{proposition}
\begin{proof}
On the embedded Hilbert scheme use the universal family
$f:\mathcal X\to B$ near $[X]$. For $j=2,3$ the maps
\[
 S_j\otimes\OO_B\longrightarrow f_*\OO_{\mathcal X}(j)
\]
are surjections of vector bundles after shrinking, with formation
commuting with base change. Indeed higher cohomology vanishes
on the given fiber and restriction of forms is surjective there.
Their kernels give a morphism to $\mathcal I$ by multiplication
of sections. The resulting quadrics generate the full ideal
sheaf near the fiber. To see this, map the bundle of quadrics
twisted by $-2$ on the ambient projective space into the ideal
sheaf. Its reduction surjects onto the fiber ideal since the
family is flat and the fiber ideal is quadratically generated.
The support of the cokernel misses the fiber by Nakayama's lemma.
Its image on the base is closed by properness and can be removed.

For the other direction work first over the local ring $A$ of
$\mathcal I$ at $(U,H)$. The universal multiplication
$V\otimes U'\to H'$ is surjective by reduction and has a free
kernel $\mathcal K'$, commuting with reduction. Let $B'$ be the
quotient of the polynomial ring over $A$ by the ideal generated
by $U'$. We show that each $B'_j$ is free over $A$. This is
immediate through degree two. For $j\ge3$ form
\[
 S_{j-3}\otimes\mathcal K'\xrightarrow{d_1}S_{j-2}\otimes U'
                       \xrightarrow{d_0}S_j.
\]
The composite vanishes over $A$ since $H'$ is a subbundle of $S_3$.
After reduction this is \eqref{source:linear}. Choose vectors in
the first term whose images reduce to a basis of the image of
$\overline d_1$. Supplement their images in the middle term by
vectors whose reductions complete that basis. The resulting
vectors form a basis over $A$ by an invertible determinant.
The supplementary vectors have independent images under
$\overline d_0$ by exactness in the middle. Their images over $A$
therefore extend to a basis of $S_j$, while $d_0$ kills all the
first vectors. This identifies $\im d_0$ with a direct summand,
so $B'_j$ is free of rank $\dim R_j$.

It follows that $\Proj B'$ is flat over $A$. On a standard chart
the coordinate ring is the filtered colimit of the $B'_j$ under
successive multiplications by the chart variable, and hence is flat.
The same projective family defined by the universal quadrics exists
over $\mathcal I$. The calculation over $A$ shows flatness at
every point over $(U,H)$, since base localization there preserves
the relevant local rings. The flat locus is open for this morphism
of finite presentation over a Noetherian base. By properness the
complement has closed image missing $(U,H)$. Shrinking the base
once therefore suffices for the entire projective family, with
no need to intersect infinitely many open sets obtained degree
by degree. Its Hilbert polynomial is locally constant and agrees
with that of $X$ at the given point. We have obtained a morphism
to the required Hilbert scheme.

Starting on the Hilbert scheme, the recovery of the ideal sheaf
by quadrics proves that the composite is the identity. Starting
on the incidence, shrink so that multiplication maps $V\otimes U'$
onto $H'$ and so that the constructed family lands in the Hilbert
open just used. The recovered kernels contain $U'$ and $H'$,
respectively, since the quadrics and their products vanish on
the family. Both inclusions are between subbundles of the same
rank in a fixed bundle. They are isomorphisms, as one sees on
fibers and then by a unit determinant. This proves the other
identity, with all scheme structures retained.
\end{proof}

\section{The auxiliary cubic over every field}\label{ct:section}

When four section arguments are fixed and their colors vary, the
resulting tensor in the colors need not be symmetric. We first build
a symmetric cubic with four controlled ranks. The first rank controls
differences of tensors under transpositions, allowing us to use
information in symmetric powers even for tensors with ordered slots.

\subsection{The four conditions}

Let $D$ have basis $e_0,\ldots,e_5$ and $C$ be a symmetric trilinear
form satisfying
\begin{equation}\label{ct:diag}
 C(e_i,e_i,e_j)=\delta_{ij}.
\end{equation}
Thus $\rho:\Sym^2D\to D^*$ sending $uv$ to $C(u,v,-)$ takes
the six basis squares to the dual basis. In particular it is split
surjective, and the map from $D$ to $(\Sym^2D)^*$ taking slices of
$C$ is injective. Write $K=\ker\rho$. A basis, valid also over
$\ZZ$ for integral $C$, consists of
\begin{equation}\label{ct:basis}
 f_{ij}=e_ie_j-\sum_{a=0}^5 C(e_i,e_j,e_a)e_a^2,\qquad i<j.
\end{equation}
Juxtaposition of subspaces of the polynomial algebra denotes the
span of products, with no normalization by factorials.

On alternating bilinear maps $P:D\times D\to D$ put
\begin{align*}
 (\partial_C P)(u,v,w;t)
  &=C(P(u,v),w,t)+C(P(v,w),u,t)\\
  &\qquad +C(P(w,u),v,t).
\end{align*}
The first three entries are alternating, as follows by setting two
equal. Thus we have a map
\[
 \partial_C:\Hom(\textstyle\bigwedge^2 D,D)
   \longrightarrow
 (\textstyle\bigwedge^3 D)^*\otimes D^*.
\]
Alternation includes vanishing on the diagonal in characteristic two.

\begin{theorem}\label{ct:tests}
There are two explicit integral choices of $C$ satisfying
\eqref{ct:diag} such that over each field $k$ at least one of the two
has all four of the following properties.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The kernel of $\partial_C$ consists precisely of the maps
 $P_\lambda(u,v)=\lambda(u)v-\lambda(v)u$ for $\lambda\in D^*$.
\item $KD$ is the kernel of $C:\Sym^3D\to k$.
\item $\Sym^2 K\to\Sym^4 D$ is injective, so $\dim K^2=120$.
\item $K^2D=\Sym^5D$.
\end{enumerate}
\end{theorem}

\begin{proof}
The ranks to attain are respectively $84,55,120,252$.
They are upper bounds for elementary reasons. In the first map the
domain has dimension $90$, and all $P_\lambda$ are in the kernel
by cancellation in pairs. This family has dimension six, since for a
nonzero $\lambda$ one may take $u$ of value one and a nonzero $v$ of
value zero. In the second map every element of $KD$ is killed by $C$
and $\dim\Sym^3 D=56$. The last two bounds are the dimensions of
$\Sym^2 K$ and $\Sym^5 D$.

For $s\in\{1,2\}$ complete \eqref{ct:diag} by prescribing $C_s$
on the twenty strictly increasing triples of basis indices.
Number these triples lexicographically starting at $h=0$. Use on
triple $h$ the integer
\begin{equation}\label{ct:coeff}
 \big((17s+31h+sh^2+s^{2+(h\bmod 5)})\bmod 11\big)-5,
\end{equation}
with least nonnegative residues. All other values follow by symmetry.
The use of $11$ specifies a small integer list and places no condition
on the field.

For each $s$ form four matrices over $\ZZ$. Use lexicographic order
with the last index varying fastest. A monomial of degree $d$ is
indexed by the weakly increasing tuple of its $d$ factor indices.
\begin{enumerate}[label=$M_{\arabic*}$,leftmargin=3em]
\item This $120\times90$ matrix has rows $(a,b,c,t)$ with $a<b<c$
 and columns $(i,j,l)$ with $i<j$. Its entry is
 \[
  \sum_{(x,y,z)}
    (\delta_{xi}\delta_{yj}-\delta_{xj}\delta_{yi})C_s(e_l,e_z,e_t),
 \]
 summing over the three cyclic rotations of $(a,b,c)$.
 This is the matrix of $\partial_{C_s}$.
\item Use as the $90$ rows the coefficient lists of $f_{ij} e_t$,
 with $56$ columns in degree three.
\item Let $f_\alpha$ be the ordered list from \eqref{ct:basis}.
 Use the $120$ products $f_\alpha f_\beta$, $\alpha\leq\beta$,
 as coefficient rows with $126$ columns in degree four.
\item Use the $720$ products $f_\alpha f_\beta e_t$,
 $\alpha\leq\beta$, as rows with $252$ columns in degree five.
\end{enumerate}
The last three matrices record multiplication by rows. For example,
the coefficient of a monomial in $f_\alpha^2$ includes both
orders of any two distinct terms yielding that monomial.

For an auxiliary prime $q$ select the pivot columns of $M_i$ and of
its transpose over $\mathbb F_q$, without column exchanges. Use the
latter list as row indices and the former as column indices in the
original integer matrix. Denote by $d_i(s,q)$ the absolute determinant
of the resulting minor, and put
\[
 D(s,q)=\prod_{i=1}^4d_i(s,q).
\]
We take $D(s,q)$ only when all the pivot counts are the stated target
ranks. Table~\ref{ct:table} gives the integer calculation. The
residues are included for ease of checking the ordering.
They are not used to deduce the gcd.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{cc|rrrr|rr}
$s$ & $q$ & $d_1$ & $d_2$ & $d_3$ & $d_4$ & digits & bits\\
\hline
1&3&853047&264975&525700&101372&337&1118\\
1&5&730434&235176&525700&482382&341&239\\
2&2&991641&933832&208639&676792&380&1
\end{tabular}
\caption{The four absolute determinants modulo $1\,000\,003$, the
 decimal length of the full product, and the binary length of the
 running gcd of full products.}\label{ct:table}
\end{table}

We give reproduction instructions. In the following pseudocode,
indices begin at zero. The input to $\mathrm{pivots}$ is copied
and reduced modulo $q$. Every operation inside it takes place in
the prime field.
{\small
\begin{verbatim}
pivots(A,q):
    L = empty list
    h = 0
    for j from 0 through ncols(A)-1:
        if h == nrows(A): break
        if A[i,j] == 0 for all i >= h: continue
        i = first row >= h with A[i,j] != 0
        exchange rows h and i
        row h = row h / A[h,j]
        for i from h+1 through nrows(A)-1:
            row i = row i - A[i,j] * row h
        append j to L
        h = h + 1
    return L
\end{verbatim}
}
For clarity one may compute each absolute integer determinant using
rational row reduction. Keep the pivot rows unscaled in this
routine. Its output is integral because row additions leave the
determinant unchanged and row interchanges preserve its absolute
value.
{\small
\begin{verbatim}
minor(B):
    v = 1
    for j from 0 through nrows(B)-1:
        i = first row >= j with B[i,j] != 0
        exchange rows j and i
        v = v * B[j,j]
        for i from j+1 through nrows(B)-1:
            r = B[i,j] / B[j,j]       (exact rational)
            row i = row i - r * row j
    return abs(v)
\end{verbatim}
}
The pivot always exists here. Independent columns numbering the rank
give a basis of the column space modulo $q$. Restriction to a basis
of rows is injective on this column space, since all other rows are
combinations of the chosen rows. Thus the intersection minor is
already nonsingular modulo $q$.

{\small
\begin{verbatim}
g = 0
for (s,q) in [(1,3),(1,5),(2,2)]:
    P = 1
    construct M1,M2,M3,M4 using s
    for (M,r) in [(M1,84),(M2,55),(M3,120),(M4,252)]:
        I = pivots(transpose(M),q)
        J = pivots(M,q)
        assert length(I) == length(J) == r
        d = minor(M[I,J])
        record d modulo 1000003
        P = P * d
    assert P modulo q != 0
    g = gcd(g,P)
    record decimal length of P and binary length of g
assert g == 1
\end{verbatim}
}
Here $M[I,J]$ denotes all intersections of the two lists of indices.
The final positive gcd has binary length one, hence equals one.
In every positive characteristic some product remains nonzero, so
\emph{the same} $C_s$ works for the four ranks. In characteristic
zero either choice works. This proves the theorem.
\end{proof}

\begin{remark}\label{ct:base}
Over the localization $\ZZ[1/D(s,q)]$ all four chosen minors are
units. The certificate gives a cover of $\Spec\ZZ$ by three
principal opens on each of which one may use a fixed array of
integers. Choosing the cubic in the residue field and lifting that
same array to a local test ring works even in mixed characteristic.
\end{remark}

\subsection{From symmetric powers to ordered slots}

Fix $C$ as in Theorem~\ref{ct:tests}. Denote by $\widetilde K$
the kernel of $D\otimes D\to D^*$ induced by $C$.
This is the preimage of $K$ under $D\otimes D\to\Sym^2D$.
Before handling arbitrary four-linear forms we identify the symmetric
ones annihilating $K^2$. Write
\[
 (\lambda\odot C)(u_1,u_2,u_3,u_4)=
 \sum_{a=1}^4\lambda(u_a)C(u_1,\ldots,\widehat{u_a},\ldots,u_4).
\]
Each summand kills $K^2$ after passing to the ordered preimages of its
two factors, because one pair lies entirely in the cubic. For
$i\ne j$ we have
\begin{equation}\label{ct:eval}
 (\lambda\odot C)(e_i,e_i,e_i,e_j)=\lambda(e_j).
\end{equation}
By the third rank condition the space of symmetric four-linear forms
annihilating $K^2$ has dimension $126-120=6$. Thus these are precisely
the $\lambda\odot C$, uniquely.

\begin{theorem}[Ordered four-tensor identity]\label{ct:ordered}
Let $B$ be a four-linear form on $D$. Suppose that for each of the
three partitions of the slots into pairs, the restriction of $B$ to
$\widetilde K\otimes\widetilde K$ in those pairs vanishes. Then
there are unique $\lambda_1,\ldots,\lambda_4\in D^*$ such that
\begin{equation}\label{ct:expand}
 B(u_1,u_2,u_3,u_4)=
 \sum_{a=1}^4\lambda_a(u_a)C(u_1,\ldots,\widehat{u_a},\ldots,u_4).
\end{equation}
Conversely every such expansion satisfies the three vanishing conditions.
\end{theorem}

\begin{proof}
The converse holds term by term, since one of the two pairs must lie
entirely in $C$. For the forward direction, $u\otimes v-v\otimes u$
belongs to $\widetilde K$. By hypothesis the difference under exchange
of the first two slots therefore factors in the remaining two slots
through $(D\otimes D)/\widetilde K=D^*$. Write
\[
 B(u,v,w,t)-B(v,u,w,t)=C(P_{12}(u,v),w,t)
\]
for the resulting alternating map $P_{12}$. For distinct slots $a,b$
use the same convention with $u$ in slot $a$ and $v$ in slot $b$.
In particular $P_{ba}=-P_{ab}$.

Exchange the first and third entries via three successive exchanges
of adjacent entries, passing through $(v,u,w,t)$ and $(v,w,u,t)$.
Telescoping and comparing with the direct exchange gives
\begin{equation}\label{ct:telescope}
 C((P_{13}-P_{23})(u,w),v,t)
 =C(P_{12}(u,v),w,t)+C(P_{12}(v,w),u,t).
\end{equation}
Put $Q=P_{13}-P_{23}-P_{12}$ and set $v=u$. This gives
$C(Q(u,w),u,t)=0$. Replacing $u$ by $u+t$ and subtracting the two
individual identities yields
\[
 C(Q(u,w),t,t)=-C(Q(t,w),u,t)=0.
\]
The second equality uses the same vanishing with the first argument
$t$ and the last $u$. Taking $t$ successively through the basis in
\eqref{ct:diag} shows $Q=0$. This step uses no division by two.

Substituting back into \eqref{ct:telescope} now gives
$\partial_C P_{12}=0$. Applying the same reasoning after permuting the
slots, we obtain for all distinct $a,b,c$
\[
 P_{ac}=P_{ab}+P_{bc},\qquad
 P_{ab}(u,v)=\lambda_{ab}(u)v-\lambda_{ab}(v)u
\]
by Theorem~\ref{ct:tests}(1). The functionals are unique, so they
satisfy the same additive identity. Put $\lambda_4=0$ and take
$\lambda_a=\lambda_{a4}$ for $a\ne4$. Then
$\lambda_{ab}=\lambda_a-\lambda_b$ for every ordered pair.

Subtracting the right side of \eqref{ct:expand} with these coefficients
kills every transposition difference. The remainder is symmetric
and retains the vanishing conditions. Since $\widetilde K$ maps onto
$K$, the remainder annihilates $K^2$. By \eqref{ct:eval} and the
dimension calculation it equals $\lambda\odot C$ for some $\lambda$.
Add $\lambda$ to all four coefficients. This proves existence.
For a zero expansion the differences force all four coefficients
to coincide, and \eqref{ct:eval} forces their common value to vanish.
\end{proof}

\subsection{Why six colors appear}

The size of this particular auxiliary space is forced already by
the ordered identity.

\begin{proposition}\label{ct:minimal}
Among nonzero finite-dimensional spaces $D$ carrying a symmetric cubic
with surjective pair map $D\otimes D\to D^*$, the least dimension
for which the conclusion of Theorem~\ref{ct:ordered} holds for every
$B$ satisfying its hypotheses, including uniqueness, is six.
\end{proposition}

\begin{proof}
Write $r=\dim D$ and $a=\binom r2$. Surjectivity gives
$\dim K=a$. Every symmetric four-linear form annihilating $K^2$
satisfies the hypothesis of the ordered identity. If the expansion
is unique, permuting the slots of a symmetric form shows that all
four coefficients must be equal. Thus
\[
 \binom{r+3}{4}-\binom{a+1}{2}
 \ \leq\ \dim(\Sym^4 D/K^2)\ \leq\ r.
\]
For $r=2,3,4,5$ the left side is respectively $4,9,14,15$,
always larger than $r$. For $r=1$ the coefficient space has
dimension four and the entire four-tensor space has dimension one,
so uniqueness is impossible. Theorem~\ref{ct:ordered} attains six.
\end{proof}

This minimality concerns the ordered identity. Other constructions of
Gorenstein algebras need not pass through such an auxiliary cubic.

\section{A quartic made from surface multiplication}\label{sec:object}

We bring the two inputs together. Work at the embedded surface of Section~\ref{source:section}, over its residue field $\kappa$, and take $m=\dim V\ge6$. Fix a cubic satisfying Theorem~\ref{ct:tests} in this field. Write
\[
 \begin{gathered}
 r=\dim D=6,\qquad W=V\otimes D,\qquad Y=R_3^*,\\
 E=W\oplus Y,\qquad N=rm+\dim R_3,\qquad T=\Sym E .
 \end{gathered}
\]
Use $ai$ as a shorthand for $a\otimes i\in W$. Give $T$ the bidegree that counts the arguments from $W$ and $Y$ separately. Our $F\in T_4^*$ is supported in bidegree $(3,1)$ and is determined by
\begin{equation}\label{eq:quartic}
            F(ai,bj,ck,y)= C(i,j,k)y(abc).
\end{equation}
The right side is symmetric in the three simultaneous pairs. Hence it defines a functional on $\Sym^3 W\otimes Y$, which is a direct summand of $T_4$ in every characteristic. This definition uses no operation of averaging over the position of $y$.

\subsection{Apolar multiplication}

Extend $F$ to $T$ by zero outside degree four and set
\[
 J=\Ann(F)=\{u\in T:F(uv)=0\text{ for all }v\in T\}.
\]
Associativity of multiplication makes this an ideal. It is bihomogeneous since one can test each bidegree separately. Every element of degree above four belongs to $J$, and on the quotient the pairing
\[
                 (T/J)_i\times(T/J)_{4-i}\longrightarrow\kappa
\]
is perfect by construction. Thus the positive part is the unique maximal ideal and the only socle is the top line. Indeed a lower homogeneous socle element would pair to zero with the entire complementary degree. The socle is graded, so this also excludes any additional inhomogeneous socle element.

\begin{proposition}\label{prop:shape}
The quotient $T/J$ has Hilbert function $(1,N,b,N,1)$, where
$b=2r\dim R_2$. In particular $F$ is concise and gives a point of $\mathcal C_{N,b}$.
\end{proposition}
\begin{proof}
Contraction against $y\in Y$ detects $y$ since $C$ is nonzero and triple products span $R_3$. To detect $\sum a_i\otimes e_i$ contract with $be_j,ce_j,y$ for a basis color $e_j$. This gives $y(a_jbc)$ by \eqref{ct:diag}. Multiplication by nonzero $b,c$ is injective since $R$ is a domain. The two contraction maps have images in different bidegrees, giving $J_1=0$.

In $\Sym^2 E$ the only nonzero part of the pairing joins the summands $\Sym^2 W$ and $W\otimes Y$. The map from the first into the dual of the second factors as
\[
 \Sym^2 W\twoheadrightarrow R_2\otimes D^*
       \lhook\joinrel\longrightarrow \Hom(W,R_3).
\]
The first arrow sends $(ai)(bj)$ to $ab\otimes C(i,j,-)$. It is onto since sections multiply onto $R_2$ and each dual basis element occurs for a repeated color. The next arrow evaluates $q\otimes\lambda$ on $ck$ as $cq\lambda(k)$. Injectivity follows by testing one color at a time. The transpose contributes the same rank in a different summand, which proves the formula.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.22cm,y=.84cm, every node/.style={font=\small}]
\fill[sea!13] (2,4) rectangle (4,6);
\fill[sea!13] (0,2) rectangle (2,4);
\draw[ink] (0,0) grid[step=2] (6,6);
\foreach \a/\b in {1/{\Sym^2 W},3/{W Y},5/{\Sym^2 Y}}{
\node at (\a,6.5) {$\b$};\node[anchor=east] at (-.1,6-\a) {$\b$};}
\foreach \x/\y in {1/5,1/1,3/3,3/1,5/5,5/3,5/1}\node at (\x,\y) {$0$};
\node at (3,5) {$P$};\node at (1,3) {$P^{\mathsf t}$};
\end{tikzpicture}
\caption{The middle pairing at the distinguished point. Both shaded blocks have rank $r\dim R_2$. Perturbations in the full quartic space can change the unshaded entries as well.}
\end{figure}

\subsection{Tests supplied by the kernel}

Here are the relations that will be used repeatedly. Products of two elements of $Y$ lie in $J_2$. For a point $p$ of $X$ with a trivialization of its hyperplane line, write $e_p\in Y$ for evaluation in degree three. Then $(ai)e_p\in J_2$ whenever $a(p)=0$. Also
\[
       (ai)(bj)-(bi)(aj)\in J_2.
\]
A relation in $U$ may be placed in the two section slots with colors fixed, or a relation in the ordered kernel of $D\otimes D\to D^*$ in the two color slots with sections fixed. Both give elements of $J_2$. On three arguments from $W$ the quotient by the kernel of contraction is exactly $R_3$, because the remaining argument lies in $Y$ and \eqref{eq:quartic} maps onto $R_3$. These tests follow directly from the product formula and are valid with coincident arguments.

We will first recover the surface from the rank scheme at $F$. The proof then returns to the same kernel relations to study the deformations that are invisible in a homogeneous rank problem.

\section{Recovering the surface incidence from a mixed component}\label{mx:three}

The first comparison takes place entirely in one bidegree. A quartic
supported on three copies of $W$ and one of $Y$ amounts to a linear map
\[
 M:\Sym^3 W\longrightarrow Y^*.
\]
We often display its three arguments separately. Write $\kappa$ for the
residue field and $S_0:\Sym^3 V\to R_3=Y^*$ for multiplication. Our
distinguished map is
\[
 M_0(ai,bj,ck)=C(i,j,k)S_0(a,b,c),
 \qquad ai=a\otimes i.
\]
Letters $a,b,c$ in arguments denote sections in $V$. Put
$t=r\dim R_2$, so that the middle rank of the quartic will be $2t$.
We consider the exact rank $t$ locus for
\begin{equation}\label{mx:pair}
 P_M:\Sym^2 W\longrightarrow\Hom(W,Y^*),\qquad
 u\longmapsto M(u,-).
\end{equation}
All rank conditions below use minors with their scheme structure.

At the distinguished point this map is the composite
\[
 \Sym^2 W\twoheadrightarrow
 \Sym^2 V\otimes\Sym^2 D\twoheadrightarrow
 R_2\otimes D^*\lhook\joinrel\longrightarrow\Hom(W,R_3).
\]
The first arrow sends $(ai)(bj)$ to $ab\otimes ij$, so the spanning
monomials have preimages in every characteristic. The next arrow
uses multiplication and $C$. The final arrow sends $q\otimes\lambda$
to the rule $ck\mapsto cq\,\lambda(k)$. It is injective by the domain
property of $R$, as one may fix a single nonzero $c$ and vary $k$.
In particular the rank really is $t$.

Our aim is to recover both kernels $U$ and $H$ in a neighborhood of
this point, allowing smooth changes of parameters. There are two
possible sources of spurious deformations. A perturbation of $M$
may cease to be a product in the displayed coordinates. Even if it
is a product, taking several copies of a matrix could in principle
change the ideal of minors. We treat the first issue by an explicit
transverse calculation and the second by pivot elimination.

\subsection{Two families of relations}

The kernel of $P_{M_0}$ contains the pairs
\begin{align}
 &(ai)(bj)-(bi)(aj), \label{mx:swap}\\
 &\sum_{\nu}(ai_\nu)(bj_\nu),\qquad
 q=\sum_{\nu}i_\nu j_\nu\in K. \label{mx:color}
\end{align}
Scalar coefficients are included in the vectors. For the second
family it suffices to use the lifts of $q$ given by a fixed linear
section $ \Sym^2D\to D\otimes D$ of the quotient map. The ambiguity
between two such lifts is spanned by the first family.

For $E\in\operatorname{End}(W)$ let $E\cdot M_0$ be the sum of the
three insertions of $E$ in $M_0$. We use $C\otimes S_1$ for the map
whose value on $ai,bj,ck$ is $C(i,j,k)S_1(a,b,c)$, and similarly
for other products.
\begin{proposition}\label{mx:linear}
Suppose $B:\Sym^3W\to R_3$ satisfies
\[
 P_B(u)\in\im P_{M_0}
 \quad\text{for all }u\text{ in \eqref{mx:swap} and \eqref{mx:color}}.
\]
Then
\begin{equation}\label{mx:result}
 B=E\cdot M_0+C\otimes S_1+C_1\otimes S_0
\end{equation}
for some $E\in\operatorname{End}(W)$,
$S_1:\Sym^3V\to R_3$ and $C_1:\Sym^3D\to\kappa$.
\end{proposition}
Importantly, these two tests make no use of the kernel coming from
$U$. The product factors can therefore vary freely during the
calculation, before imposing the equations of the incidence.

\begin{lemma}\label{mx:glue}
Let $h:V\times V\to R_2$ be alternating bilinear, and suppose
\begin{equation}\label{mx:coc}
 b h(a,c)=c h(a,b)+a h(b,c)
\end{equation}
in $R_3$ for all $a,b,c$. Then
$h(a,b)=b\beta(a)-a\beta(b)$ for an endomorphism $\beta$ of $V$,
unique modulo scalar endomorphisms.
\end{lemma}
\begin{proof}
On the open set $X_s$ where a section $s$ of the embedding bundle
is invertible in a local frame, use $\beta_s(a)=h(a,s)/s$.
Equation \eqref{mx:coc} with middle argument $s$ gives the required
identity on this open set. For two such choices their difference
$\delta$ satisfies $b\delta(a)=a\delta(b)$. Taking $b$ invertible
locally expresses $\delta(a)$ as $a$ times a regular function
independent of $a$. The function is unique, since the linear sections
have no common zero. These functions on overlaps form an additive
cocycle. The vanishing of $H^1(X,\mathcal O_X)$ lets us adjust
the maps by local multiples of evaluation so that they glue.
Indeed the nonvanishing opens of a basis are affine with affine
intersections. Now $H^0(X,\mathcal O_X(1))=V$ gives the desired
endomorphism. Identities of sections give identities in $R$ since
$I$ is the homogeneous ideal of $X$. For uniqueness the same
difference argument gives a global function, hence a scalar.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{mx:linear}]
We first separate the changes of coordinates that are visible in
the interchange of two $V$ arguments. By \eqref{mx:swap} there are
unique values $h_{ij,k}(a,b)\in R_2$ with
\[
 B(ai,bj,ck)-B(bi,aj,ck)=c h_{ij,k}(a,b).
\]
They are multilinear in the displayed arguments and alternating in
both $a,b$ and $i,j$. In fact $B$ is symmetric under simultaneous
interchange of sections and colors, and multiplication by any
nonzero section is injective. Interchange the first and third
sections while leaving the colors in place. The same difference
can be computed by the three adjacent interchanges $12,23,12$.
The three terms so obtained are
\[
 c h_{ij,k}(a,b),\qquad b h_{jk,i}(a,c),\qquad
 a h_{ij,k}(b,c).
\]
Their sum is $b h_{ik,j}(a,c)$. Taking $b=a\ne0$ and cancelling $a$
gives
\begin{equation}\label{mx:add}
 h_{ik,j}=h_{ij,k}+h_{jk,i}.
\end{equation}
Substitution back yields \eqref{mx:coc} for every $h_{ij,k}$.

By Lemma~\ref{mx:glue} each $h_{ij,k}$ determines a class in
$\operatorname{End}(V)/\kappa\operatorname{id}$. On a basis of $D$
choose endomorphisms $G_{i,jk}=G_{i,kj}$ whose differences
$G_{i,jk}-G_{j,ik}$ represent these classes. To see existence,
take each unordered multiset of three basis indices separately.
Use one of its distinct indices as origin, assign it zero, and
assign to every other index the class of its difference with the
origin. Equation \eqref{mx:add} gives all the required differences.
Repeated indices present no additional condition, by alternation.
Lift the classes arbitrarily and extend trilinearly. Subtracting
the resulting terms gives
\begin{equation}\label{mx:expansion}
\begin{split}
 B(ai,bj,ck)={}&bcG_{i,jk}(a)+acG_{j,ik}(b)\\
 &+abG_{k,ij}(c)+H_{ijk}(a,b,c).
\end{split}
\end{equation}
Here $H_{ijk}$ denotes a remainder, unrelated to the ideal piece $H$.
The first three terms have the prescribed interchange differences,
so the remainder is symmetric in the three sections alone. Its
simultaneous symmetry makes it symmetric in the colors alone as well.

We next separate the part of the remainder that can vary with the
color relations. Contract the first two colors against $q\in K$ as
in \eqref{mx:color}, keeping $k$ fixed. The first two terms on the
right of \eqref{mx:expansion} are multiples of $c$ with coefficients
independent of $c$. Thus for $G=G_{k,q}$ and a bilinear $L$ valued
in $R_2$,
\[
 H_{q,k}(a,b,c)=cL(a,b)-abG(c).
\]
The symmetry in $a,b$ implies that $L$ is symmetric. Interchanging
$a,c$ gives
\[
 c\big(L(a,b)+bG(a)\big)=a\big(L(c,b)+bG(c)\big).
\]
The quotients $(L(c,b)+bG(c))/c$ on $X_c$ therefore agree and give
a section $\gamma(b)$ of $\mathcal O_X(1)$, linear in $b$. Hence
$L(a,b)=a\gamma(b)-bG(a)$. Symmetry of $L$ shows that
$a(\gamma+G)(b)=b(\gamma+G)(a)$. As in the uniqueness assertion
of Lemma~\ref{mx:glue}, $\gamma+G=\lambda\operatorname{id}$ for a
scalar $\lambda$. In particular
\[
 H_{q,k}(a,b,c)=\lambda abc-bcG(a)-acG(b)-abG(c).
\]

Let $\mathcal B=\Hom(\Sym^3V,R_3)$ and put
\[
 \Delta(G)(a,b,c)=bcG(a)+acG(b)+abG(c).
\]
In the quotient of $\mathcal B$ by
$\kappa S_0+\im\Delta$ the map $ijk\mapsto H_{ijk}$ annihilates
$KD$. By test (2) of Theorem~\ref{ct:tests} this map factors
through $C$. Choose a lift $S_1$ of its value on a triple with
$C$-value one. The remaining part of $H$ takes values in
$\kappa S_0+\im\Delta$. Lift it linearly through
$\kappa\oplus\operatorname{End}(V)$, for instance on a monomial
basis of $\Sym^3D$. This gives a scalar trilinear form $C_1$ and
a symmetric trilinear family of endomorphisms. Adding this family
to $G_{i,jk}$ in \eqref{mx:expansion} leaves the remainder
\[
 C(i,j,k) S_1(a,b,c)+C_1(i,j,k)abc.
\]
This lifting procedure works even if $\Delta$ has a scalar kernel.

Finally apply \eqref{mx:color} again. With the adjusted $G$ the
condition becomes
\[
 abG_{k,q}(c)=cL_1(a,b)
\]
for some $L_1$ valued in $R_2$. Fix nonzero $a,b$. In the fraction
field the rule on $c$ is multiplication by $L_1(a,b)/(ab)$.
On each $X_c$ this multiplier is $G_{k,q}(c)/c$, a regular
function of degree zero. It is therefore constant on $X$.
Project all the endomorphisms $G_{k,ij}$ onto a fixed complement
to the scalars. The removed contributions to \eqref{mx:expansion}
sum to a symmetric color form times $abc$ and can be added to $C_1$.
The projected family now vanishes identically on $K$ in its last
two indices. It factors through $ij\mapsto C(i,j,-)\in D^*$.
By finite-dimensional duality this is precisely the datum of
$E:W\to W$ satisfying
\[
 G_{k,ij}(c)=
 (\operatorname{id}_V\otimes C(i,j,-)) E(ck).
\]
The three terms in \eqref{mx:expansion} are the three insertions of
$E$. This proves \eqref{mx:result}.
\end{proof}

\subsection{Transverse elimination before the rank equations on the factors}

We return to free coordinates over $\ZZ$. Introduce a scalar form
$C'$ on $\Sym^3D$ and a map $S':\Sym^3V\to Y^*$, varying freely
except for $C'(e_0,e_0,e_0)=1$. This normalization fixes the
reciprocal scaling of the two factors. The differential of
$(C',S')\mapsto C'\otimes S'$ is injective here. Indeed evaluation
on the three colors $e_0$ detects the entire $S'$ variation. Once
that is zero, the nonzero multiplication $S_0$ detects the entire
$C'$ variation.

Supplement the differential columns at $(C,S_0)$ by a maximal
independent selection of infinitesimal elementary matrix changes of
$W$ modulo their span. Complete this list to a basis by coordinate
vectors in the space of maps $M$, and write $L_0$ for the free
coordinate space spanned by those last vectors. All these selections
are made by a minor in the residue field. They specify coordinate
lists over $\ZZ$ without lifting the point. Let $g$ be the identity
plus arbitrary entries in the selected matrix positions, on the
open set where it is invertible. The map
\begin{equation}\label{mx:slice}
 (g,C',S',w)\longmapsto g^*(C'\otimes S'+w),
 \qquad w\in L_0,
\end{equation}
where $g^*$ means substitution in the arguments, is \'etale at the
indicated point by the invertible Jacobian. Substitution induces
invertible basis changes on both sides of \eqref{mx:pair}. The
pulled-back rank equations are thus independent of $g$.

Set $M=C'\otimes S'+w$. Choose $t$ pivot columns of $P_M$ and $t$
rows witnessing their independence at $M_0$. Denote the matrix of the
columns by $A_M$ and the projection onto the chosen rows by $\pi$.
Define on the entire pivot open
\[
 Q_M=1-A_M(\pi A_M)^{-1}\pi.
\]
This endomorphism kills the chosen columns. The rank equations impose
$Q_M P_M=0$ by Lemma~\ref{lem:pivot}.

Use the pairs $u$ in \eqref{mx:swap} and \eqref{mx:color} with the
kernel of the \emph{varying} color map in place of $K$. We can use
a regular basis of this kernel near $C$, by the pivot of the color
map on the squares of basis elements. Choosing basis arguments
elsewhere gives finite lists representing all the tests at the point.
Every such pair satisfies $P_{C'\otimes S'}(u)=0$ identically,
without any condition on the rank of $P_{S'}$. Thus among the
consequences of the rank equations we have
\[
 Q_M P_M(u)=Q_M P_w(u)=0.
\]
These equations are in the ideal of the coordinates of $w$. Their
differential in $w$ at the point sends $B\in L_0\otimes\kappa$
to the list $Q_{M_0}P_B(u_0)$, where $u_0$ denotes specialization.
A vector in the kernel satisfies Proposition~\ref{mx:linear} since
$\ker Q_{M_0}=\im P_{M_0}$. The space in \eqref{mx:result} is
already spanned by the chosen product and matrix columns. Indeed a
variation of the normalized coordinate of $C$ can be absorbed by
scalar variation of $S_0$. Hence $B=0$ by construction of $L_0$.
Lemma~\ref{lem:cut} forces $w=0$ in the local rank scheme. This
argument uses the actual equations vanishing on the product family,
even at products whose pair rank exceeds $t$.

\begin{proposition}\label{mx:inc}
The exact rank $t$ locus of \eqref{mx:pair} at $M_0$ is smoothly
equivalent to the incidence of $(U,H)$ at the surface point.
\end{proposition}
\begin{proof}
After the preceding elimination use the pair matrix
$P_{S'}:\Sym^2 V\to\Hom(V,Y^*)$ defined by the same rule as
\eqref{mx:pair}. The matrix $P_{C'\otimes S'}$ is obtained from
the tensor product of $P_{S'}$ and the surjection
$\Sym^2D\to D^*$ by precomposing with the split surjection
$\Sym^2W\to\Sym^2V\otimes\Sym^2D$. Both splittings can be chosen
on our open set. Row and column operations therefore give $r$
copies of $P_{S'}$ and zero columns. Choose an invertible pivot of
size $\dim R_2$ in $P_{S'}$. Using this pivot in each copy gives
a pivot of size $t$, and its residual block consists of copies of
the residual block for $P_{S'}$ and zeros. The two residual ideals
are equal. In particular, repeated blocks have introduced no powers
of the equations.

The map $S'$ is surjective on an open neighborhood. Take
$H'=\ker S'$ and $U'=\ker P_{S'}$, both subbundles of the prescribed
ranks. By definition $VU'\subset H'$. In addition $S'$ gives a
frame $\Sym^3 V/H'\simeq Y^*$. Conversely, a point of the incidence
and such a frame give $S'$ by composition. Its pair matrix kills
$U'$, hence factors through a free local quotient of rank $\dim R_2$.
The chosen pivot makes the induced map on that quotient split
injective, so its pair kernel is exactly $U'$. These constructions
are inverse over arbitrary local test rings. The remaining parameters
are the frame, the normalized color coordinates and the selected
matrix entries, subject only to open conditions. Each choice is
smooth. Together with the \'etale map \eqref{mx:slice} this proves
the comparison.
\end{proof}

\section{The remaining quartic components}\label{mx:other}

We now allow all five bidegrees. At $F$ the middle pairing has
kernel $J_2$. In the decomposition
\[
 \Sym^2(W\oplus Y)=\Sym^2W\oplus(W\otimes Y)\oplus\Sym^2Y
\]
its only nonzero blocks are $P_{M_0}$ and its transpose between
the first two summands. The derivative of the middle rank condition
on a quartic variation $G$ is therefore
\begin{equation}\label{mx:jj}
 G(J_2J_2)=0.
\end{equation}
Indeed pivot elimination restricts the varying pairing to the two
kernels at the point. Since $J_2$ is bigraded, we may analyze
\eqref{mx:jj} separately in each bidegree.

Two evident families of solutions are infinitesimal substitutions
of a map $W\to Y$ or $Y\to W$. We call these shears. In the
first case the variation is supported on $W^4$, in the second on
$W^2Y^2$. Here and below a slot count denotes the corresponding
symmetric component. We will prove that the shears account for
everything outside $W^3Y$. The calculation may be made after
extension of the residue field to its algebraic closure, since
the spaces and maps under consideration are given by linear
algebra over that field of definition.

\subsection{Four arguments in \texorpdfstring{$W$}{W}}

Fix $a,b,c,d\in V$ and view $G(ai,bj,ck,dl)$ as an ordered tensor
in the four colors. Each ordered relation in $\widetilde K$ gives
a member of $J_2$ on the corresponding two arguments, because the
product of the two sections is fixed. Equation \eqref{mx:jj} permits
the use of the ordered identity of Theorem~\ref{ct:ordered}.
By uniqueness and permutation of the four arguments we have
\begin{equation}\label{mx:four}
\begin{split}
 G(ai,bj,ck,dl)={}&\alpha(a;b,c,d)(i) C(j,k,l)\\
 &+\alpha(b;a,c,d)(j) C(i,k,l)\\
 &+\alpha(c;a,b,d)(k) C(i,j,l)\\
 &+\alpha(d;a,b,c)(l) C(i,j,k).
\end{split}
\end{equation}
The coefficient rule $\alpha$ takes values in $D^*$ and is symmetric
in its last three section arguments. It is multilinear because the
inverse to the ordered expansion is linear on its image.

For a quadratic relation $\sum_\nu c_\nu d_\nu\in U$ we must show
\[
 P=\sum_\nu\alpha(a;b,c_\nu,d_\nu)=0.
\]
Put $Q=\sum_\nu\alpha(b;a,c_\nu,d_\nu)$. The sum of the last pairs
$(c_\nu k)(d_\nu l)$ lies in $J_2$ for all $k,l$. Contract the first
two colors with an ordered relation in $\widetilde K$ and sum
\eqref{mx:four} over $\nu$. The last two terms vanish separately
under this color contraction. It follows that
\[
 P(i)C(j,k,l)+Q(j)C(i,k,l)
\]
annihilates $\widetilde K$ in $i,j$. Skew differences give
\[
 (P-Q)(i)C(j,-,-)=(P-Q)(j)C(i,-,-).
\]
Independent $i,j$ yield independent slices of $C$ by surjectivity
of the pair map, so $P=Q$. Now for $q\in K$ the same test gives
$C(\partial_P q,k,l)=0$, where $\partial_P$ is the derivation on
$\Sym D$ with $\partial_P i=P(i)$. Hence $\partial_P K=0$.

Suppose $P\ne0$. Write $D=D_0\oplus\langle e\rangle$ with
$D_0=\ker P$ and $P(e)=1$. The coefficient of $eD_0$ in each
element of $K$ is zero, by projecting its derivative to $D_0$.
In particular
\[
 K\subset \Sym^2D_0+\langle e^2\rangle
\]
even in characteristic two. Then $K^2$ contains only even powers
of $e$, and the independent subspaces $e\Sym^3D_0$ and $e^3D_0$
survive in $\Sym^4D/K^2$. Their dimensions sum to
$\binom{r+1}{3}+r-1>r$, contrary to test (3) of
Theorem~\ref{ct:tests}. This proves $P=0$.

Since $I_3=VU$, the last three arguments of $\alpha$ descend to
$R_3$. Consequently there is a linear map $A:W\to Y$ with
\[
 A(ai)(bcd)=\alpha(a;b,c,d)(i).
\]
Its four insertions in $F$ give \eqref{mx:four}. Uniqueness in the
ordered identity and generation of $R_3$ by triple products prove
that this shear map into quartic variations is injective.

\subsection{Coefficients at distinct points}

For a geometric point of $X$ take a nonzero representative $z\in V^*$
and write $y_z\in Y$ for evaluation in degree three. Thus
$y_z(abc)=z(a)z(b)z(c)$. These vectors span $Y$ after passage to the
algebraic closure. Indeed a section annihilated by every evaluation
is zero on the reduced variety $X$. For future use we spell out the
extension principle behind the argument.

\begin{lemma}\label{mx:extend}
Let $E$ be a finite-dimensional vector space. Suppose a coefficient
$L(z,z')\in E$ on ordered distinct points is regular in local frames
and transforms by the rule
\[
 L(sz,s'z')=s^u(s')^v L(z,z')
\]
for nonzero scalings, with $u,v\ge0$. Then it is given uniquely by
an element of $E\otimes R_u\otimes R_v$, evaluated on $z,z'$.
In particular, a variable of weight zero contributes only constants.
\end{lemma}
\begin{proof}
In local frames the rule is precisely the transition law of a section
of $E\otimes\mathcal O_{X\times X}(u,v)$ off the diagonal, using the
external tensor product of the two indicated twists. The diagonal
has codimension two because $X$ is a surface. A locally free sheaf on
the smooth integral product has the same sections here as on the
entire product. Indeed in an affine trivialization each coordinate
is a rational function regular at every height-one prime, and a
Noetherian normal domain is the intersection of its height-one
localizations inside its fraction field. The extensions agree by
density. The formula for global sections of an external tensor
product over a field and projective normality give the asserted
space, with $R_0$ the ground field.
\end{proof}

\subsection{Two arguments of each kind}

Fix $i,j\in D$ and two distinct points. Set
\[
 B_{ij}(a,b)=G(ai,bj,y_z,y_{z'}).
\]
The relation \eqref{mx:swap} belongs to $J_2$, as does $y_zy_{z'}$,
so $B_{ij}$ is symmetric in $a,b$ even when the colors are held fixed.
If $z(a)=z'(b)=0$, both $(ai)y_z$ and $(bj)y_{z'}$ belong to $J_2$,
as one sees by pairing against two further $W$ arguments.
Thus $B_{ij}$ vanishes on $\ker z\times\ker z'$.

Complete $z,z'$ to a basis of $V^*$ and use the dual basis in $V$.
The vanishing just proved confines entries to the first row or
the second column. Symmetry confines them also to the first column
or the second row. Only the two diagonal entries remain. Symmetry in
the evaluation arguments gives the unique expression
\begin{equation}\label{mx:two}
 B_{ij}=L_{ij}(z,z')\,z'\otimes z'
       +L_{ij}(z',z)\,z\otimes z .
\end{equation}
A relation in $\widetilde K$ in the two color positions gives an
element of $J_2$ for any fixed sections, and $y_zy_{z'}\in J_2$.
By independence of the two diagonal tensors each coefficient
annihilates that color kernel. Thus
\[
 L_{ij}(z,z')=C(i,j,L(z,z'))
\]
for a unique $D$-valued $L$.

The diagonal tensors remain independent off the diagonal of
$X\times X$. Solving for their coefficients on the opens of
nonvanishing two-row minors gives regular functions in local frames.
The passage from $L_{ij}$ to $L$ is a fixed linear operation.
On scaling $z,z'$ the left side of \eqref{mx:two} has weights
$(3,3)$ while $z'\otimes z'$ has weights $(0,2)$. Consequently $L$
has weights $(3,1)$. Lemma~\ref{mx:extend} gives
\[
 L\in D\otimes R_3\otimes V\simeq\Hom(Y,W).
\]
For the corresponding map $A:Y\to W$ we have
$(z'\otimes\operatorname{id}_D)A(y_z)=L(z,z')$. Substituting
$A(y_z)$ in $F$ and leaving $y_{z'}$ in place gives
$z'(a)z'(b)C(i,j,L(z,z'))$. The other substitution gives the other
term of \eqref{mx:two}. Equality on distinct points extends to
all pairs by density, and then to all arguments by spanning. The
uniqueness of $L$ also proves injectivity of this shear.

\subsection{At least three arguments in \texorpdfstring{$Y$}{Y}}

With three $Y$ arguments, fix $i$ and $y\in Y$. The linear form
$a\mapsto G(ai,y_z,y_{z'},y)$ vanishes on $\ker z$, since
$(ai)y_z$ then belongs to $J_2$ and $y_{z'}y$ always does. It
also vanishes on $\ker z'$. For distinct points the two hyperplanes
span $V$. Density and spanning finish this case as before.
The component on four $Y$ arguments vanishes directly since
$\Sym^2Y\subset J_2$.

\subsection{Eliminating the extra components over the local ring}

\begin{theorem}\label{mx:quartic}
At $F$ the exact rank $2t$ locus of the middle quartic catalecticant
is smoothly equivalent over $\ZZ$ to the incidence at $(U,H)$.
\end{theorem}
\begin{proof}
Choose a coordinate complement to both shear images in the sum of
the four components outside $W^3Y$. Write $z$ for its coordinates
and $M$ for the entire $W^3Y$ component. The two groups of shears
act by successive triangular changes of variables on $M+z$.
Their parameters together with $M,z$ give an \'etale chart of
the ambient quartic space at the point. Indeed the differential
in the shear parameters is injective by the preceding arguments,
and the other columns complete it to a basis. The coordinate
complement, as in \eqref{mx:slice}, uses a choice of indices over
$\ZZ$. The middle pairing changes by congruence, so the rank
condition is independent of both groups of shear parameters.

Choose $t$ monomials in $\Sym^2W$ and $t$ in $W\otimes Y$ paired
invertibly at $F$. Their combined principal submatrix gives the
middle pivot. In the Schur complement on the remaining monomials
retain for now all entries \emph{except} the block between
$\Sym^2W$ and $W\otimes Y$ and its transpose. Every retained
entry vanishes identically at $z=0$ for arbitrary $M$ on the pivot
open. Indeed the unsliced pairing there has zero rows and columns
on $\Sym^2Y$, and the pivot and its inverse both have the form
\[
 \begin{pmatrix}0& *\\ *&0\end{pmatrix}.
\]
Multiplication in the pivot correction preserves this pattern on the
first two summands. This argument does not assume rank $t$ for $P_M$.

The retained equations have injective differential in $z$ at the point.
To see this, correct each complementary monomial by pivot monomials
to pair to zero with the pivot. At $F$ these corrected vectors form
a basis of $J_2$, each in its original bidegree. The derivative of
a residual entry is evaluation of the varying pairing on the two
corrected vectors, since terms differentiating either vector pair
with a kernel vector. The omitted blocks can detect only $W^3Y$
variations. Hence a variation in $z$ killed by the retained equations
satisfies \eqref{mx:jj} in full. By the four component calculations
it is a shear and therefore zero in the chosen complement.

Lemma~\ref{lem:cut} now sets $z=0$ scheme-theoretically. The omitted
blocks are precisely the residual matrix of $P_M$ and its transpose,
as follows by eliminating the two off-diagonal pivots. Thus the
remaining equations are exactly those of Proposition~\ref{mx:inc}.
The \'etale chart and the free shear parameters provide the required
smooth comparison.
\end{proof}

\section{The square of the apolar ideal and the negative tangents}
\label{neg:section}

The comparison with a full Hilbert scheme must account for changes
of the embedded algebra which do not preserve its grading. The directions that could cause problems for the filtration by powers of the homogeneous maximal ideal
are those that lower degree. We compute all such directions. Throughout
this section $E=W\oplus Y$, $T=\Sym E$, $J=\Ann(F)$ and $A=T/J$.
The base field is $\kappa$.

For a linear form $\lambda$ on $E$ and a symmetric $d$-linear form
$G$ put
\[
 (\lambda\odot G)(v_0,\ldots,v_d)
 =\sum_{\nu=0}^d\lambda(v_\nu)
     G(v_0,\ldots,\widehat v_\nu,\ldots,v_d).
\]
This notation agrees with that used for the auxiliary cubic.
Write $\partial_\lambda$ for the constant derivation of $T$ taking
$v\in E$ to $\lambda(v)$. Directly on products of generators one has
\[
 (\lambda\odot G)(f)=G(\partial_\lambda f)
 \qquad(f\in T_{d+1}).
\]
In particular no identification of symmetric tensors with symmetrized
products by averaging is needed.

\begin{theorem}\label{neg:main}
The map $\lambda\mapsto\lambda\odot F$ is an isomorphism
\[
 E^*\ \xrightarrow{\ \sim\ }\ ((T/J^2)_5)^*,
 \qquad (T/J^2)_d=0\quad(d\ge6).
\]
Consequently the negative part of $\Hom_T(J,A)$ is concentrated in
degree $-1$, where it consists precisely of the $N$ independent
infinitesimal translations.
\end{theorem}

\subsection{Why the square suffices}

The relative tangent space of the Hilbert scheme in the given fibre
is $\Hom_T(J,A)$. Indeed in a first-order flat deformation each
$f\in J$ lifts to a relation $f-\epsilon g$, with $g$ well defined
modulo $J$. The map $f\mapsto g\bmod J$ is $T$-linear. Conversely
given such a map, these relations together with $\epsilon J$ form an
ideal in $T[\epsilon]/(\epsilon^2)$, and a vector space complement of
$J$ in $T$ gives a free basis of its quotient after choosing a basis of
that complement. To check independence, reduce a relation first
modulo $\epsilon$, then use that a pure $\epsilon$-multiple in the
ideal belongs to $\epsilon J$.

Every such tangent map factors through $J/J^2$ by $T$-linearity.
For $s>0$, composition with the socle functional gives an isomorphism
\begin{equation}\label{neg:duality}
 \Hom_T(J,A)_{-s}\ \simeq\
 ((J/J^2)_{4+s})^*=((T/J^2)_{4+s})^*.
\end{equation}
Here the subscript on Hom means lowering degrees by $s$. For an
explicit inverse, extend a functional $L$ on $(J/J^2)_{4+s}$ by zero
in other degrees. For $\bar f\in J/J^2$ take the unique element
$\delta(\bar f)\in A$ with
\[
 F(a\delta(\bar f))=L(a\bar f)\quad(a\in A),
\]
where $F$ on $A$ is extended by zero below the top degree.
Existence and uniqueness follow from the perfect multiplication
pairing. Moving a factor between $a$ and $\bar f$ proves $A$-linearity,
and the complementary degrees of the pairing give the asserted degree
shift. The last equality of \eqref{neg:duality} uses $A_{4+s}=0$.

For $s=1$ the functional $\lambda\odot F$ kills $(J^2)_5$ by Leibniz's
rule, since each differentiated product retains a factor in $J$.
Its tangent map is $\partial_\lambda$ on $J$ followed by reduction
modulo $J$. These are the infinitesimal translations, with sign
depending on the choice of translation of the ambient coordinates.
It remains to show their independence, exhaust degree five, and
exclude degree six. Vanishing in higher degrees will follow from
generation of $T$ in degree one.

\subsection{The available relations}

All the linear algebra assertions can be checked after extension to
an algebraic closure of $\kappa$. Such extension commutes with the
kernels, images and products of spaces defining the homogeneous pieces
under consideration. We work over this closure until the end of the
calculation. Write $x_i=x\otimes i\in W$ for $x\in V$, $i\in D$.
Thus the color indices in this notation can be arbitrary vectors.
For $a\in Y$ we have
\[
 F(a,x_i,v_j,w_k)=C(i,j,k)a(xvw),
\]
and the other bidegrees vanish. The ideal $J$ is bihomogeneous,
since the possible contractions of $F$ in distinct bidegrees land in
distinct bidegrees whenever they are nonzero. Hence the functionals
on $T_5$ killing $(J^2)_5$ can be treated one component at a time,
according to the number of arguments in $Y$.

We use the following consequences of the displayed formula.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Sym^2Y\subset J_2$. For a point of $X$ with representative
 $z\in V^*$ we have $x_i y_z\in J_2$ whenever $z(x)=0$.
\item For fixed $x,v$ the map $D\otimes D\to T_2$ given by
 $i\otimes j\mapsto x_i v_j$ takes $\widetilde K$ into $J_2$.
 In particular $x_i v_j-x_j v_i\in J_2$.
\item The kernel of
 \begin{equation}\label{neg:triple}
  \Sym^3W\longrightarrow R_3,\qquad
  x_i v_j w_k\longmapsto C(i,j,k)xvw
 \end{equation}
 is $J_3\cap\Sym^3W$. The map is onto, since triple products
 span $R_3$ and $C$ takes the value one.
\end{enumerate}
Since $J_1=0$, the relevant constraint in degree five is annihilation
of $J_2J_3$. In particular a functional subject to this constraint
kills the product of any two quadratic relations with a linear form.

\subsection{Degree five with at least two arguments in $Y$}

Let $P$ be a symmetric five-linear form killing $J_2J_3$.
Four or five arguments in $Y$ give zero by two quadratic relations.
For three arguments in $Y$, take two of them to be $y_z,y_{z'}$
from distinct points. In
\[
 P(y_z,y_{z'},a,x_i,v_j)
\]
the linear form in $x$ vanishes on $\ker z$ by the relation
$x_i y_z\in J_2$, since the product $y_{z'}a v_j$ belongs to $J_3$.
It also vanishes on $\ker z'$. These are distinct hyperplanes, so
the value is zero. Pairs of distinct points are dense in $X\times X$
and the evaluations span $Y$, giving vanishing on the entire component.

With two arguments $a,b\in Y$, the relation
$\Sym^2Y\cdot(J_3\cap\Sym^3W)$ and \eqref{neg:triple} give a unique
linear map $\psi:\Sym^2Y\to Y$ such that
\begin{equation}\label{neg:two}
 P(a,b,x_i,v_j,w_k)=C(i,j,k)\psi(a,b)(xvw).
\end{equation}
Take $a=y_z$ and $b=y_{z'}$ from distinct points. The two quadratic
relations $a x_i$ and $b v_j$ show that the right side vanishes when
$z(x)=z'(v)=0$. Choosing colors on which $C$ is one shows this for
the trilinear form $(x,v,w)\mapsto\psi(a,b)(xvw)$ itself.

Choose coordinates on $V$ starting with $z,z'$ in the dual basis.
Any triple of basis vectors other than the pure first and pure second
triples can be permuted so the first vector is killed by $z$ and the
second by $z'$. Indeed, if only the first two indices occur and both
occur, use them in reverse order. If a third index occurs, it can
play either role and any other vector can take at least one role.
By symmetry only the two pure coefficients can remain. As the map
$\Sym^3V\to R_3$ is surjective, we have proved
\[
 \psi(y_z,y_{z'})=
 L(z,z')y_z+L(z',z)y_{z'}.
\]
Here the two vectors are independent, and the coefficient of the
second is determined from that of the first by symmetry.

Solving by invertible two-row minors makes $L$ regular in local
frames off the diagonal. Scaling the representatives by $s,s'$ gives
$L(sz,s'z')=(s')^3L(z,z')$. By Lemma~\ref{mx:extend} with weights
$(0,3)$ there is a single $\lambda_Y\in R_3=Y^*$ with
$L(z,z')=\lambda_Y(y_{z'})$. The identity extends by density and
spanning to
\[
 \psi(a,b)=\lambda_Y(b)a+\lambda_Y(a)b.
\]
It gives precisely the two-$Y$ component of $\lambda_Y\odot F$,
extending $\lambda_Y$ by zero on $W$. The coefficient at distinct
points determines $\lambda_Y$ uniquely, even when the diagonal
values of this expression all vanish in characteristic two.

\subsection{Degree five with one argument in $Y$}

Fix $a=y_z$. For $x\in\ker z$ the product $a x_i$ belongs to $J_2$.
As in \eqref{neg:two}, the remaining three arguments factor through
\eqref{neg:triple}, giving a unique $\psi_{x,i}\in Y$ with
\begin{equation}\label{neg:one}
 P(a,x_i,v_j,w_k,u_l)=C(j,k,l)\psi_{x,i}(vwu).
\end{equation}
The dependence on $x_i$ is linear on $(\ker z)\otimes D$.
If also $z(v)=0$, exchange $x_i$ and $v_j$. We obtain
\[
 C(j,-,-)\psi_{x,i}(vwu)= C(i,-,-)\psi_{v,j}(xwu).
\]
For $i\ne0$ choose $j$ independent of $i$. The two slices are
independent by \eqref{ct:diag}, hence $\psi_{x,i}(vwu)=0$. For
$i=0$ this is automatic. Thus the symmetric trilinear form induced
by $\psi_{x,i}$ factors in each argument through $V/\ker z$.
It is a scalar multiple of $z$ evaluated in all three arguments.
Equivalently
\[
 \psi_{x,i}=\mu_z(x_i)y_z,\qquad
 \mu_z\in ((\ker z)\otimes D)^*.
\]

Extend $\mu_z$ arbitrarily to a linear form on $W$, and set it zero
on $Y$. In the evaluation of $(\mu_z\odot F)(a,x_i,v_j,w_k,u_l)$
with $z(x)=0$, the only surviving term is
$\mu_z(x_i)F(a,v_j,w_k,u_l)$. Subtracting this translation from
$P$ therefore leaves, at the fixed $a$, a symmetric four-linear form
on $W$ vanishing whenever any argument belongs to $(\ker z)\otimes D$.
It factors through four copies of
\[
 W\to D,\qquad x_i\longmapsto z(x)i.
\]
The resulting symmetric form on $D$ kills $K^2$. Indeed one can take
the same $x$ with $z(x)=1$ in each of the four slots and insert two
ordered lifts of color relations in the two pairs. Each gives an
element of $J_2$, and the subtracted translation itself kills $J^2$ in
degree five. The calculation preceding Theorem~\ref{ct:ordered}
now identifies the residual form with $\eta_z\odot C$ for a unique
$\eta_z\in D^*$. Composing $\eta_z$ with the displayed map and adding
it to the chosen extension gives a functional $\lambda_z\in W^*$ with
\begin{equation}\label{neg:solution}
 P(y_z,-,-,-,-)=(\lambda_z\odot F)(y_z,-,-,-,-)
 \quad\text{on }W^4.
\end{equation}

The final solution is independent of the extension. Indeed any
solution of the homogeneous system has zero restriction to
$(\ker z)\otimes D$ by \eqref{neg:one}, using the surjectivity of
\eqref{neg:triple}. It then comes from a functional $\eta$ on $D$
with $\eta\odot C=0$, hence $\eta=0$ by \eqref{ct:eval}.

It remains to make the solution independent of the point. The
coefficient matrix of \eqref{neg:solution} and its prescribed vector
are regular in local frames, and both scale by the same factor on
rescaling $z$. The matrix has full column rank everywhere by the
uniqueness just proved. Its maximal minors give an open cover on
which the solutions are regular, and uniqueness glues the solutions
to a regular map $X\to W^*$. As $X$ is integral and projective this
map is constant. Denote the value by $\lambda_W$. Since the $y_z$
span $Y$, the one-$Y$ component is exactly the translation
$\lambda_W\odot F$ with $\lambda_W$ extended by zero on $Y$.

\subsection{Five arguments in $W$}

Fix five sections of $V$ in order. Vary only their colors, obtaining
a five-linear form $B$ on $D$. We cannot assume that $B$ is symmetric
in those colors. For the first two slots, the difference
$x_i v_j-x_j v_i$ belongs to $J_2$. On the remaining slots any
combination of colors killed by $C$ gives a cubic relation by
\eqref{neg:triple}. Thus
\[
 B(i,j,k,l,h)-B(j,i,k,l,h)=A_{12}(i,j)C(k,l,h)
\]
for an alternating bilinear scalar form $A_{12}$. There are analogous
forms for all pairs. Exchanging slots one and three by the three
successive swaps $12,23,12$ yields
\begin{align*}
 A_{13}(i,k) C(j,l,h)
 &=A_{12}(i,j) C(k,l,h)+A_{23}(i,k) C(j,l,h)\\
 &\qquad + A_{12}(j,k) C(i,l,h).
\end{align*}
For three distinct basis colors $i,j,k$ the slices as functions of
$l,h$ are linearly independent. It follows that $A_{12}(i,j)=0$
on distinct basis colors. Alternation handles the diagonal, so
$A_{12}=0$. The argument applies to every pair. Thus $B$ is
symmetric.

As in the preceding calculation, two ordered lifts of elements of
$K$ give two quadratic relations even with the section arguments
fixed separately. Hence $B$ kills $K^2D$, which is all of $\Sym^5 D$
by Theorem~\ref{ct:tests}(4). This proves vanishing on $W^5$, since
simple tensors span $W$.

Combining the components, $P=(\lambda_W+\lambda_Y)\odot F$ uniquely.
The uniqueness in the two separate bidegrees proves injectivity
without any use of ordinary polarization.

\subsection{Excluding a further degree}

We isolate the nonvanishing statement that prevents a degree-six
functional from having only translation contractions.

\begin{lemma}\label{neg:restriction}
Let $L\subset E$ have codimension at most two. Both $F$ and
$F_w=F(w,-,-,-)$ for every nonzero simple $w=x_i\in W$
have nonzero restrictions to $L$ in all their remaining slots.
\end{lemma}

\begin{proof}
Choose three colors on which $C$ is nonzero. For $F_w$ prescribe the
first color to be $i$, which is possible by injectivity of the slice
map. For every other required color $j$ the space of $v\in V$ with
$v_j\in L$ has dimension at least $m-2$. Fix nonzero section
arguments in these spaces except for one argument which we allow to
vary. Include the prescribed $x$ in the contraction case.
Multiplication by the fixed product is injective on the varying
space since $R$ is a domain. The resulting products in $R_3$ span
at least $m-2>2$ dimensions. But $Y\cap L$ has annihilator of
dimension at most two in $R_3$. Thus some product pairs nontrivially
with a member of $Y\cap L$, proving both assertions.
\end{proof}

Let $P$ now be a symmetric six-linear form killing $(J^2)_6$.
For $v\in E$, contraction with $v$ kills $(J^2)_5$, hence
\[
 P(v,-)=\lambda_v\odot F
\]
for a unique $\lambda_v\in E^*$ depending linearly on $v$.
Exchange $v,w$ and put the other four entries in
$\ker\lambda_v\cap\ker\lambda_w$. Only the terms involving
$\lambda_v(w)$ and $\lambda_w(v)$ can remain. By
Lemma~\ref{neg:restriction} we get $\lambda_v(w)=\lambda_w(v)$.
Cancelling the corresponding terms in the unrestricted identity gives
\begin{equation}\label{neg:last}
 \lambda_v\odot F_w=\lambda_w\odot F_v .
\end{equation}

Suppose $\lambda_v\ne0$ and take a nonzero simple $w\in W$.
If $\lambda_w$ is independent of $\lambda_v$, take one argument of
\eqref{neg:last} in $\ker\lambda_w$ of $\lambda_v$-value one, and
the other three in the joint kernel. The equality forces $F_w$ to
vanish there, contrary to Lemma~\ref{neg:restriction}. Consequently
on a fixed copy $V\otimes i$ with $i\ne0$ the linear map
$w\mapsto\lambda_w$ takes values in the line spanned by $\lambda_v$.
Since $m>1$ choose a nonzero $w$ in its kernel on that copy. This
time \eqref{neg:last} gives $\lambda_v\odot F_w=0$. Testing on one
argument of $\lambda_v$-value one and three in $\ker\lambda_v$
contradicts the same lemma.

Thus every $\lambda_v$ is zero, and $P=0$. We have $(J^2)_6=T_6$,
so multiplication by the generators gives $(J^2)_d=T_d$ for every
$d\ge6$. Together with \eqref{neg:duality} and descent of the
linear algebra to $\kappa$, this completes the proof of
Theorem~\ref{neg:main}.

\subsection{Persistence on the rank scheme}

There is a relative consequence of the computation. A fibrewise
dimension count for a cokernel can miss torsion along a nonreduced
base. Here the translations supply a family of functionals that
allows a stronger assertion. In particular the negative tangent
calculation remains valid for quartics on the rank scheme losing
the decomposition into $W$ and $Y$.

\begin{corollary}\label{neg:open}
On the scheme of quartic functionals with middle rank exactly $b$,
there is an open neighborhood of the constructed point with the
following property. Write $\mathcal F$ for the universal functional,
$\mathcal T$ for the polynomial algebra on the given free module
$\mathcal E$ of generators, and $\mathcal J$ for the apolar ideal.
There is an isomorphism
\[
 (\mathcal T/\mathcal J^2)_5\ \simeq\ \mathcal E,
 \qquad (\mathcal T/\mathcal J^2)_d=0\quad(d\ge6).
\]
These identifications hold after arbitrary base change, using the
apolar ideal of the pulled-back functional. The isomorphism in
degree five pairs the class of $f$ with $\lambda\in\mathcal E^*$
by $\mathcal F(\partial_\lambda f)$.
\end{corollary}

\begin{proof}
Shrink to the open where the first contraction has full column rank
and some value of the quartic on a monomial is a unit. The third
contraction is the transpose of the first. Together with the
scheme-theoretic middle rank condition, this gives matrices of
locally split constant rank in every degree. Indeed the appropriate
invertible minor gives a pivot and the next minors kill the residual
block. Thus each homogeneous piece of $\mathcal J$ is a locally split
kernel commuting with arbitrary base change. Each piece of the
quotient by its square is the cokernel of a sum of product maps
from these kernels. Formation of these cokernels also commutes
with arbitrary base change.

The pairing in the assertion defines a map
$\theta:\mathcal T_5\to\mathcal E$ by finite free duality.
Leibniz's rule gives $\theta((\mathcal J^2)_5)=0$ over the base
ring itself, since a differentiated product still has a factor
annihilating the functional. By Theorem~\ref{neg:main} the map
$\theta$ is surjective at the given point. On a smaller open it is
split surjective and the kernel $\mathcal B$ commutes with base
change. Consider
\[
 \mathcal J_2\otimes\mathcal J_3\longrightarrow\mathcal B.
\]
This map is onto in the specified fibre by the same theorem. Its
cokernel therefore vanishes on a neighborhood by Nakayama's lemma.
Since $\mathcal J_1=0$, the image is exactly $(\mathcal J^2)_5$.
This proves the isomorphism in degree five. In degree six the
entire cokernel vanishes in the fibre, hence on a further open.
All higher degrees follow at once by multiplication. This uses
only finitely many open conditions.
\end{proof}

The complementary pairings of the universal quotient on this open
are perfect by the same split contraction matrices. The inverse to
\eqref{neg:duality} therefore applies over local base rings without
any field hypothesis. In particular all negative maps in a pulled-back
family are still translations. The next comparison concerns a
different issue. It must control deformations in the full Hilbert
scheme before one knows whether they are described by a family
of quartics at all.

\section{Returning to the full Hilbert scheme}\label{full:section}

The construction now admits a general formulation. It uses only the graded Hilbert function, the socle pairing and the calculation of negative tangents. In particular we can forget both the surface and the color space for this step.

\begin{theorem}[Local comparison for quartics]\label{th:full}
Let $F$ be a concise quartic functional in $N$ variables over a field, with middle rank $b$ and apolar ideal $J$ in $T=\Sym E$. Put $\ell=2+2N+b$. Suppose the entire negative part of $\Hom_T(J,T/J)$ consists of the $N$ independent constant derivatives modulo $J$. Then $\mathcal H_{N,\ell}$ at $[J]$ and $\mathcal C_{N,b}$ at $F$ have the same type over $\ZZ$.

More precisely, on a suitable open chart a scheme of filtered quotients with a perfect functional is smooth of relative dimension $\ell$ over the filtered quotients and is open in
\[
               \mathcal C_{N,b}\times\Aff^{\binom{N+3}{3}} .
\]
Translation from the product of the filtered quotients with $\Aff^N$ to the full Hilbert scheme is \'etale at the point with translation zero.
\end{theorem}

Here and below we use the points determined by the given field-valued data. The hypotheses on a graded ideal may be tested over an extension field because the maps and the graded pieces determining them are finite linear systems. We first describe the filtered quotients precisely.

\subsection{Coordinates for embedded quotients}

Choose a list $\mathcal B$ of monomials mapping to a graded basis of $T/J$. Include $1$ and the $N$ variables, then $b$ quadrics, $N$ cubics and a single quartic. These are ordinary monomials, so the list can be used over $\ZZ$. Work on the Hilbert open on which they give a basis of the universal quotient. On a free module with basis indexed by $\mathcal B$ write
\[
                    u v=\sum_{w\in\mathcal B} a_{uv}^w w .
\]
We use the equations of a commutative associative multiplication with unit the vector $1$, together with equations that each basis monomial evaluated in the variable vectors is the corresponding basis vector. One can choose any one bracketing for each evaluation. These finitely many equations represent the open exactly. Indeed every such table determines a surjective homomorphism from the polynomial algebra, since every basis vector occurs as a monomial in the variables. The kernel gives the quotient and determines the table uniquely. Conversely the monomial basis trivializes the tautological bundle on this open and gives the coefficients functorially. No change of basis has been divided out.

Give the entry $a_{uv}^w$ weight
\[
                         \deg w-\deg u-\deg v.
\]
All equations are homogeneous for these possibly negative weights. For associativity the intermediate degree cancels on each side. For monomial evaluation every path of successive products has weight equal to output degree minus monomial degree. A nonzero prescribed constant occurs only at weight zero. At a homogeneous point all entries of nonzero weight vanish.

The closed subscheme of this chart cut out by all entries of negative weight will be denoted by $\mathcal P$. A table on it is filtered in the following decreasing sense. The submodules $B_{\ge i}$ spanned by the basis vectors of degree at least $i$ satisfy
\[
                B_{\ge i}B_{\ge j}\subset B_{\ge i+j}.
\]
The ideal generated by the variables is $B_{\ge1}$ and its $i$th power is exactly $B_{\ge i}$, since every named vector of degree at least $i$ is evaluated as a monomial of that degree. Consequently $B_{\ge5}=0$. On geometric fibers the algebra is local, supported at zero, with the prescribed Hilbert function. These assertions follow from the equations over each test ring, without imposing a separate punctuality condition.

\subsection{Tangent weights and translations}

Use the tangent description of Section~\ref{neg:section}, with the convention $f-\epsilon g$ for a relation lifting $f$ and $f\mapsto g\bmod J$ for the map. Compare also \cite{hs}. For homogeneous $f$, a variation in entries of weight $d$ changes its normal form only in degree $\deg f+d$. Conversely the normal forms of $uv$ for $u,v\in\mathcal B$ show that a degree-$d$ map varies only entries of weight $d$. Thus the convention on weights agrees with degree shift on ideal maps.

Write $\tau_h$ for translation by $h\in\Aff^N$. Infinitesimally these maps give the constant derivatives up to a common sign. They have weight $-1$. Select $N$ entries of weight $-1$ such that their differentials on these directions form an invertible matrix. Write $g$ for the column of selected entries and let $\mathcal S$ be their common zero scheme in the chart.

\begin{lemma}\label{lem:trans}
Near $[J]$ one has $\mathcal S=\mathcal P$ scheme-theoretically. The map $(h,z)\mapsto\tau_h z$ on $\Aff^N\times\mathcal S$ is \'etale at $(0,[J])$.
\end{lemma}
\begin{proof}
On the slice, retain the remaining negative entries as a vector $z_-$. Every negative-weight equation belongs to $(z_-)$ since each of its terms contains a negative entry. The derivatives of these equations on $z_-$ have full column rank. Indeed at the homogeneous point a partial derivative in an entry can be nonzero only if the weight of the equation equals the weight of that entry. Thus a vector in the kernel would be a sum of negative tangent vectors on the slice. By hypothesis the negative directions were translations, and our selection of entries detects them injectively. Lemma~\ref{lem:cut} proves the equality of schemes on a neighborhood.

To prove the second assertion work over the full Hilbert chart with variable $x$ and use $h$ as $N$ relative affine coordinates. On the open where everything is defined impose
\[
                        g(\tau_{-h}x)=0 .
\]
The Jacobian in the $h$ variables is invertible at the chosen point. These equations give an \'etale map to the chart by the relative Jacobian criterion, valid over an arbitrary possibly singular base. The isomorphism $(h,x)\mapsto(h,\tau_{-h}x)$ identifies this map with the asserted translation. This proof needs no smoothness of the Hilbert scheme.
\end{proof}

\subsection{Adding a functional}

On $\mathcal P$ take the open $\mathcal P^\vee$ in the dual of the universal quotient where a linear functional $\varphi$ makes the pairing $(u,v)\mapsto\varphi(uv)$ perfect. Here perfect means that the map to the module dual is an isomorphism. This is a single determinant condition in the monomial basis. It holds at the functional induced by $F$. The forgetful map is smooth of relative dimension $\ell$. In particular $\varphi$ is an additional parameter, with no normalization such as $\varphi(1)=1$.

Over a test ring $B$ write
\[
   L_B=B[x_1,\ldots,x_N]/(x_1,\ldots,x_N)^5 .
\]
Every quotient in $\mathcal P$ factors through $L_B$. Pulling back $\varphi$ gives a list $F_i$ of functionals in degrees $0\le i\le4$. In the other direction a list gives a symmetric pairing $\mathcal M$ on the monomials of $L_B$ by the rule
\[
     \mathcal M(p_i,q_j)=F_{i+j}(p_i q_j),\qquad F_s=0\quad(s>4)
\]
for homogeneous arguments. Its radical is an ideal by associativity. If the matrix restricted to $\mathcal B$ is invertible and its full rank is exactly $\ell$ as a scheme condition, the quotient by that ideal is free on $\mathcal B$ by Lemma~\ref{lem:pivot}. Pairing with $1$ gives back the functional. For a list obtained by pullback the radical is exactly the kernel of the original quotient, by perfectness and surjectivity. To turn these procedures into inverse morphisms we must still check the filtration and determine the exact rank condition on lists.

\subsection{The central block}

Group the basis monomials into low degrees $0,1$, middle degree $2$ and high degrees $3,4$. The low and high lists both have size $N+1$. In this order the restriction of $\mathcal M$ to the list has the form
\begin{equation}\label{eq:blocks}
        \begin{pmatrix}
           A & B_1 & D\\
           B_1^{\mathsf t} & P & 0\\
           D^{\mathsf t} & 0 & 0
        \end{pmatrix}.
\end{equation}
Restrict to the open where $P$ and $D$ are invertible. This contains our point by the graded socle pairings. In fact $P$ is a principal pivot of $B_{F_4}$, and $D$ with high columns ordered by degrees $4,3$ is block upper triangular. Its diagonal blocks are the value on the named quartic and the pairing of variables with the named cubics. Thus both invertibilities depend only on $F_4$. Solving successively in the high, middle and low rows shows that \eqref{eq:blocks} is invertible.

\begin{lemma}\label{lem:middle}
On this open the ideal of $(\ell+1)$-minors of $\mathcal M$ equals the ideal of $(b+1)$-minors of $B_{F_4}$. At any point of the corresponding scheme over a test ring the free quotient just constructed is filtered in the sense defining $\mathcal P$.
\end{lemma}
\begin{proof}
There are no extra low monomials. For a high monomial outside the list, subtract the unique combination of named high monomials matching its pairings against the low list, using $D$. All other pairings already vanish by degree, so the corrected monomial is in the radical. For a quartic only the named quartic is needed, since the linear arguments pair to zero and the linear-cubic block is invertible.

Now let $u$ be an extra quadratic. Subtract its unique correction in the middle list using $P$ so as to kill all its pairings with the middle list. The result pairs to zero with high monomials. Subtract the correction in the high list, using $D$, that kills its low pairings. This last correction affects no pairings against quadrics. For two extra quadrics $u,v$ the resulting entry is therefore
\[
 B_{F_4}(u,v)- B_{F_4}(u,\mathcal B_2)
                 P^{-1}B_{F_4}(\mathcal B_2,v),
\]
where $\mathcal B_2$ denotes the named quadrics. These are all the possibly nonzero entries of the residual block of $\mathcal M$. Lemma~\ref{lem:pivot} applied to the two matrices proves the equality of ideals. Once the entries vanish, each monomial is expressed in the quotient using named elements of at least its own degree. Applying this to the products of basis monomials gives the filtration.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:full}]
All corrections use inverses of the indicated units and commute with base change. Thus the constructions give mutually inverse maps of open charts. On the side of the lists there are exactly the middle rank equations for $F_4$. The lower terms are free and contribute
\[
 \sum_{j=0}^3\binom{N+j-1}{j}=\binom{N+3}{3}
\]
coordinates. The projection from $\mathcal P^\vee$ to $\mathcal P$ and the projection from $\Aff^N\times\mathcal P$ to $\mathcal P$ are smooth. Together with Lemma~\ref{lem:trans} they give all the claimed comparisons.
\end{proof}

\begin{corollary}\label{cor:local}
There is an open neighborhood of the constructed point in the full Hilbert scheme all of whose geometric points represent local Gorenstein algebras of Hilbert function $(1,N,b,N,1)$. Every component through the point has this property on a dense open.
\end{corollary}
\begin{proof}
Take the image of a neighborhood in $\mathcal P^\vee$ under the smooth projection, then the image of its product with the translation space restricted to the \'etale open. These images are open. Over geometric points in the image one can choose a lift after passing to an algebraic closure, by finite type. Translation preserves the abstract algebra, the filtration gives its Hilbert function, and the perfect pairing gives the Gorenstein property. Indeed under this pairing the annihilator of the maximal ideal identifies with the dual of the residue field. The component assertion follows by intersection with the open.
\end{proof}

\subsection{An explicit \'etale model without an auxiliary functional}

The smooth comparison can be sharpened by choosing a unique functional in the table coordinates. Denote the named basis quartic by $q_*$ and let $\mathcal C^1$ be the principal chart of the projectivized rank scheme obtained by setting $F_4(q_*)=1$ and inverting the two pivots of \eqref{eq:blocks}. Define
\[
       a_2=\binom{N+1}{2}-b,\qquad
       a_3=\binom{N+2}{3}-N.
\]

\begin{proposition}\label{prop:exact}
In the situation of Theorem~\ref{th:full}, with the same basis, there is an \'etale morphism from an open neighborhood of the distinguished point in
\[
                   \mathcal C^1\times\Aff^{a_2+a_3+N}
\]
to $\mathcal H_{N,\ell}$ taking that point to $[J]$. The point on $\mathcal C^1$ is the functional normalized by its value on $q_*$. The affine coordinates can be taken to be zero there.
\end{proposition}
\begin{proof}
On $\mathcal P$ take the functional $\varphi_*$ that extracts the coefficient of $q_*$ in the given basis. It is perfect at the homogeneous point, by the graded pairing and the nonzero value of the original $F$ on $q_*$. Restrict to the open on which the two pivots for this choice remain invertible. The section choosing $\varphi_*$ is identified with its image by the forgetful map.

On the list side of Lemma~\ref{lem:middle} this section is given by equations specifying exactly the values on the named monomials. They set the constant term and linear terms to zero, set the named quadratic and cubic values to zero, and normalize the named quartic value to one. These conditions suffice because the quotient is free on the named basis and the list pulls back the functional. There are exactly $a_2$ other quadratic and $a_3$ other cubic coefficients, all free. This identifies the filtered open with $\mathcal C^1\times\Aff^{a_2+a_3}$. Applying translation as in Lemma~\ref{lem:trans} proves the result.
\end{proof}

For example, over an algebraically closed field $k$ at a rational point one can read this as an isomorphism of completed local rings of the fibers
\[
 \widehat{\OO}_{\mathcal H_{N,\ell,k},[J]}
   \simeq
 \widehat{\OO}_{\mathcal C^1_k,[F]}
       [[t_1,\ldots,t_{a_2+a_3+N}]] .
\]
Indeed an \'etale map inducing an isomorphism on residue fields induces an isomorphism on completions. Proposition~\ref{prop:exact} itself is relative over the integers and does not require taking fibers.

There is a useful check by degree shifts. The duality argument of \eqref{neg:duality} gives
\[
  \dim\Hom_T(J,T/J)_i=\dim(J/J^2)_{4-i}
\]
for every integer $i$, taking out-of-range pieces as zero. For $i=1,2$ the right sides are respectively $a_3,a_2$, since $J^2$ begins in degree at least four. They vanish for larger $i$. The $N$ translations fill degree $-1$. In degree zero the tangent space of the affine rank scheme is the annihilator of $J_2^2$ in $T_4^*$ by Lemma~\ref{lem:pivot}. The normalization removes exactly the line of scalar changes, leaving dimension $\dim J_4-\dim J_2^2$. This agrees with the degree-zero term because $(J^2)_4=J_2^2$. Thus the smooth parameters in the explicit model account separately for each nonzero weight. The elimination proof is needed for the stronger assertion on local rings.

\section{Unramified lifting through socle degree three}\label{lt:start}

A single missing smooth equivalence class suffices for the lower
bound. Comparing dimensions of families of cubics and quartics would
be inconclusive because smooth equivalence can change dimensions.
Instead we ask if one can leave the characteristic of a point along
an unramified trait. For local Gorenstein algebras of socle degree at
most three we prove that one can always do this, preserving the
embedding and the local Hilbert function.

Write $\mathcal H_{N,d}=\Hilb^d(\mathbb A^N_{\ZZ}/\ZZ)$. For a scheme point $x$
let $k=\kappa(x)$ and let $A$ be its algebra of dimension $d$ over
$k$, with the prescribed $N$ algebra generators. Each local factor
$A_i$ has maximal ideal $\mathfrak m_i$ and residue field $L_i$.
Its Hilbert function is
\[
 h_i(j)=\dim_{L_i}(\mathfrak m_i^j/\mathfrak m_i^{j+1}),\quad j\ge0.
\]
Here we call $A$ \emph{short} if $\mathfrak m_i^4=0$ for all $i$.
We measure these powers before extending the field. Inseparability
can change the nilpotence order under field extension.

\begin{theorem}[Embedded unramified lift]\label{lt:lift}
Suppose $A$ is short and Gorenstein and $\operatorname{char}k=p>0$.
There exists a complete discrete valuation ring $R$ of characteristic
zero with uniformizer $p$ and residue field $k$, and a map
$\Spec R\to \mathcal H_{N,d}$ reducing to the given $\Spec k$-point.
Over $\operatorname{Frac}R$ the algebra is a product of local
Gorenstein algebras indexed by the same factors, with the same residue
degrees $[L_i:k]$ and functions $h_i$ computed over the corresponding
fields in the two fibres.
\end{theorem}

Even when a coefficient field exists in $A_i$, the given image of
$k$ can have an infinitesimal part relative to it. We lift the ring
first and then reconstruct the base map. This also allows us to use
the same $R$ for all factors.

\subsection{A table valid in residue characteristics two and three}

Let $B$ be a short local Gorenstein algebra with maximal ideal
$\mathfrak m$ and coefficient field $L$ mapping isomorphically to
$B/\mathfrak m$. Put $s=\max\{j:\mathfrak m^j\ne0\}$. The last power
is the socle $0:_B\mathfrak m$ since the latter has dimension one
over $L$. For an inverse-system approach in characteristic zero see
Elias and Rossi~\cite[Theorem 3.3]{ltER}. We retain a redundant
bilinear form to avoid division in small characteristics.

\begin{lemma}\label{lt:table}
Suppose $s=3$. There is a decomposition
\[
 B=L1\oplus X\oplus W\oplus U\oplus Lz,\qquad
 \mathfrak m^2=U\oplus Lz,\quad \mathfrak m^3=Lz,
\]
where $X,W,U\subset\mathfrak m$ and $U=X^\vee$ via multiplication
against $X$ in units of $z$. Put $V=X\oplus W$ and let $v_X$ denote
projection onto $X$. The multiplication has the form
\begin{align*}
 vv'&=T(v_X,v'_X,-)+b(v,v')z,\\
 vu&=u(v_X)z,\qquad U^2=z\mathfrak m=0,
\end{align*}
for $v,v'\in V$ and $u\in U$, with $T$ symmetric trilinear on $X$
and $b$ symmetric bilinear on $V$. The map
$\Sym^2 X\to X^\vee$ given by $xx'\mapsto T(x,x',-)$ is surjective
and $b|_{W\times W}$ is nondegenerate. Conversely any such data with
$\dim X>0$ give a local Gorenstein algebra of Hilbert function
$(1,\dim V,\dim X,1)$.
\end{lemma}

\begin{proof}
Choose complements $U$ of $Lz$ in $\mathfrak m^2$ and $V$ of
$\mathfrak m^2$ in $\mathfrak m$. An element of $U$ annihilating $V$
kills $\mathfrak m^2$ as well, hence lies in $Lz$ and vanishes.
Thus $V\times U\to Lz$ has zero right kernel. Take $W$ to be its
left kernel and $X$ a complement in $V$. Then $U=X^\vee$. Also
$U\ne0$ since $\mathfrak m^2=\mathfrak m^3$ would imply
$\mathfrak m^2=0$.

Write $vv'=Q(v,v')+b(v,v')z$ with $Q(v,v')\in U$. The coefficient
of $z$ in $vv'v''$ is $Q(v,v')(v''_X)$. It is symmetric and vanishes
when the last argument lies in $W$, hence when any argument lies
there. Perfect pairing gives $Q(W,V)=0$ and identifies $Q$ on $X$
with contraction of the resulting $T$. Products span
$\mathfrak m^2$ modulo $\mathfrak m^3$, giving surjectivity.
If $w\in W$ pairs to zero against $W$ under $b$, choose $u\in U$
with $u(x)=-b(w,x)$ for $x\in X$. Then $w+u$ annihilates $V$ and
$\mathfrak m^2$, so belongs to $Lz$ and vanishes.

Conversely the table with a unit is associative. Three arguments in
$V$ give the same value of $T$ times $z$ in either parenthesization.
For three positive arguments including one in $U$ or $Lz$, both
products vanish. The positive part has fourth power zero and
quotient $L$. Its square contains $z$ by perfect pairing and projects
onto $U$ by surjectivity, giving the claimed square and cube.
For an element annihilating the maximal ideal, the scalar part
vanishes by testing against $z$. Testing against $U$, then $W$, then
$X$ eliminates the $X$, $W$, $U$ parts in order. The socle is $Lz$.
\end{proof}

\begin{corollary}\label{lt:tablelift}
Over any discrete valuation ring $S$ with residue field $L$, the
algebra $B$ admits a finite free lift with local Gorenstein generic
fibre of the same Hilbert function and residue field
$\operatorname{Frac}S$.
\end{corollary}
\begin{proof}
In degree three choose bases for $X,W$ and the dual basis for $U$.
Lift one entry per symmetry orbit of each array $T,b$ and use it
throughout the orbit. Associativity in Lemma~\ref{lt:table} holds by
identities over $S$. Both rank requirements hold by unit minors,
hence also over the fraction field. No factor of $3!$ enters.

For $s=2$ the multiplication on a complement to $\mathfrak m^2=Lz$
in $\mathfrak m$ is a symmetric form with values in $Lz$. Its radical
is zero by the socle condition. Lift its matrix symmetrically and
retain $z\mathfrak m=0$. For $s=1$ use $S[z]/(z^2)$ since the maximal
ideal is the socle. For $s=0$ take $S$.
\end{proof}

\subsection{Recovering the ground field action}

Every field $D$ finitely generated over $\mathbb F_p$ has a separating
transcendence basis $t_1,\ldots,t_b$ and is generated over
$\mathbb F_p(t_1,\ldots,t_b)$ by a single root of a separable monic
irreducible polynomial $f$. Put
\[
 P=\ZZ[t_1,\ldots,t_b]_{(p)},\qquad
 R_D=\widehat P[Y]/(\widehat f(Y)),
\]
where the completion is $p$-adic and $\widehat f$ is any monic lift
of $f$ of the same degree. Here $P$ is a discrete valuation ring
with uniformizer $p$ since $(p)$ is a height-one prime of a
factorial ring. The algebra $R_D$ is finite free and complete over
$\widehat P$, and its reduction is $D$. Its only maximal ideal is
$pR_D$ by integrality and the residue calculation. Every nonzero
element is a power of $p$ times a unit by separatedness, and $p$ is
a nonzerodivisor. This proves the required discrete valuation
property.

\begin{lemma}\label{lt:base}
Let $E$ be a $p$-adically complete separated ring. Every map
$D\to E/pE$ lifts to a map $R_D\to E$. Also, if $B$ is a local
Artin ring of characteristic $p$ with residue field $D$, the
quotient $B\to D$ has a field section.
\end{lemma}

\begin{proof}
Lift the images of the $t_j$ arbitrarily to $E$. All elements of
$\ZZ[t_1,\ldots,t_b]$ outside $(p)$ map to units modulo $p$ and
therefore to units of $E$. The resulting map on $P$ extends to
$\widehat P$ by completeness. The chosen residue root has invertible
derivative in $E/pE$ by separability. It lifts to a root of
$\widehat f$ by successive simple-root lifting. In fact an error in
$p^nE$ is cancelled modulo $p^{n+1}E$ by subtracting the error
divided by the derivative. This produces the required map.

For the second assertion lift the $t_j$ to $B$ and start with
$\mathbb F_p[t_1,\ldots,t_b]$. Every nonzero polynomial maps to a
unit, so the rational function field embeds. The same simple-root
argument for $f$ terminates because the maximal ideal is nilpotent.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lt:lift}]
Both $k$ and each $L_i$ are finitely generated over $\mathbb F_p$
because the Hilbert scheme is of finite type and $A$ is finite over
$k$. Choose a section of $A_i\to L_i$ by Lemma~\ref{lt:base} and lift
the table over $R_{L_i}$ by Corollary~\ref{lt:tablelift}. Write
$E_i$ for this lift and put $E=\prod_i E_i$. The ring $E$ is complete
and separated for the $p$-adic topology, $p$ acts injectively, and
$E/pE=A$ as rings.

Apply Lemma~\ref{lt:base} to the original map $k\to A=E/pE$. It gives
a map $R=R_k\to E$ inducing precisely this action. We have made no
compatibility assumption on the two systems of lifted coefficients.
In particular, no step uses separability of $L_i/k$.

To see finiteness over this new base, lift a $k$-basis of $A$ to
elements $a_1,\ldots,a_d$ of $E$. For $e\in E$ expand its reduction
in this basis, lift the scalar coefficients to $R$, subtract and
divide the remainder by $p$. Iterating gives, for every $n$,
\[
 e=\sum_{j=1}^d\left(\sum_{\nu=0}^{n-1}p^\nu c_{\nu j}\right)a_j+
 p^n e_n,\qquad c_{\nu j}\in R,\quad e_n\in E .
\]
Taking the limit proves generation. Any nontrivial relation could be
divided by the power $p^m$ where $m$ is the minimum valuation of its nonzero coefficients
because $E$ is $p$-torsion free. Reduction would contradict linear
independence. Hence $E$ is free of rank $d$. The same proof applies
to each $E_i$.

Lift the $N$ coordinates arbitrarily. Some $d$ monomials in the
prescribed coordinates form a basis modulo $p$. Their evaluations
on the lifts are therefore a basis of $E$, proving the required
surjection from $R[y_1,\ldots,y_N]$. This constructs the map to the
full Hilbert scheme. Finally, inverting $p$ in $E_i$ gives the same
ring whether we start with $R$ or $R_{L_i}$. The table determines
its intrinsic Hilbert function and residue field. The dimension over
$\operatorname{Frac}R$ is the rank of $E_i$ over $R$, equal to
$[L_i:k]\sum_j h_i(j)$. Computing the dimension using the successive
quotients on the generic fibre and cancelling $\sum_j h_i(j)$ gives
the assertion on residue degrees.
\end{proof}

\begin{example}\label{lt:insep}
Take $k=\mathbb F_p(t)$, $L=\mathbb F_p(u)$ and
$A=L[\epsilon]/(\epsilon^2)$ with $t\mapsto u^p+\epsilon$.
This gives a field action since every nonzero denominator has
nonzero residue. No coefficient section compatible with this $k$
exists. Every lift of $u$ in $A$ has $p$-th power $u^p$. Yet in the
two rings constructed above we can send the lifted $t$ to
$u^p+\epsilon$ in $R_L[\epsilon]/(\epsilon^2)$, and the resulting
module over $R_k$ is free of rank $2p$. Indeed the algebra over $k$
is generated by $u$ with relation $(u^p-t)^2=0$, since it contains
$\epsilon=t-u^p$ and all nonzero polynomials in $u$ have inverses
in the finite-dimensional subalgebra they generate with $k$.
Over an algebraic closure it has length $2p$ and socle degree $2p-1$.
Thus a restriction imposed only after geometric base change could
miss some points covered by the lifting theorem.
\end{example}

\subsection{An arithmetic invariant of smooth equivalence}

For a finite type $\ZZ$-scheme $S$ at a point $s$ of characteristic
$p$, consider the existence of a lift to $W(\Omega)$ for some
algebraically closed extension $\Omega$ of $\kappa(s)$, reducing to
the indicated geometric point. Here $W$ denotes the $p$-typical Witt
ring. We only use that for perfect fields this is a complete discrete
valuation ring with uniformizer $p$ and the given residue field \cite{serre}, and
that field inclusions lift functorially. The freedom to enlarge the
field is important for a zigzag of pointed maps.

\begin{lemma}\label{lt:arith}
The existence of such a lift is invariant under pointed smooth
equivalence. Every point in Theorem~\ref{lt:lift} admits such a lift.
\end{lemma}
\begin{proof}
Composition gives descent along a pointed smooth map
$(Y,y)\to(S,s)$. Conversely, given a lift downstairs, embed
$\kappa(y)$ and $\Omega$ over $\kappa(s)$ into a common algebraically
closed field $\Omega'$. One can take an algebraic closure of a residue
field of their tensor product. Extend the lift using
$W(\Omega)\to W(\Omega')$. Start with the specified $\Omega'$-point
upstairs and use smoothness to lift it compatibly over
$W(\Omega')/p^n$ for all $n$, relative to the extended base map.
The thickenings are local, so one affine neighbourhood of $y$
suffices. Passing to the inverse limit of maps on its coordinate
ring gives a lift upstairs. For the final assertion apply
Lemma~\ref{lt:base} to the inclusion $k\to\Omega$, with
$E=W(\Omega)$, and change the base of the embedded lift.
\end{proof}

In particular $\Spec\mathbb F_p$ cannot have the smooth equivalence
class of a short Gorenstein point. Even the flat integral scheme
\[
 S_e=\Spec\ZZ[t]/(t^e-p),\qquad e\ge2,
\]
at $(p,t)$ cannot occur. It is free over $\ZZ$ by monicity and
integral by Eisenstein's criterion. A lift would give $e v_p(t)=1$
in a valuation group equal to $\ZZ$. The generic fibre is smooth
and dense, so mere specialization from characteristic zero would
miss this obstruction. This proves the arithmetic lower bound
without any theorem on smoothability.

\section{Specialization from smooth Hilbert points}\label{lt:charzero}

For a scheme $S$ of finite type over $\ZZ$, let
\[
 D(S)=\{s\in S:\operatorname{char}\kappa(s)=0
           \text{ and } S\to\Spec\ZZ\text{ is smooth at }s\}.
\]
We use the topological closure $\overline{D(S)}$ inside $S$.
Over a field of characteristic zero the corresponding set is the
smooth locus of the scheme over the field.

\begin{theorem}\label{lt:closure}
For every short Gorenstein algebra represented at $x\in \mathcal H_{N,d}$,
\[
                x\in\overline{D(\mathcal H_{N,d})}.
\]
Over a field of characteristic zero the corresponding assertion holds
with the smooth locus of the full Hilbert scheme over that field.
\end{theorem}

Being smoothable means being a limit of reduced configurations over an
algebraically closed field. Belonging to the closure in
Theorem~\ref{lt:closure} is weaker. Smooth points can occur on a
component parametrizing schemes supported at a single point, and such
points of length greater than one on an elementary component cannot
lie on the distinct component of reduced configurations. We need the
freedom to use both sources of smooth points.

\subsection{Changing generators and taking disjoint unions}

Let $f:Y\to S$ be smooth. Smoothness of $S$ over the ground base at
$f(y)$ is equivalent to smoothness of $Y$ there at $y$, by composition
and smooth descent. For descent one restricts to the smooth open
upstairs and uses its image, an open neighbourhood of $f(y)$ covered
smoothly by that open. Moreover, for any subset $E\subset S$,
\[
             f^{-1}(\overline E)=\overline{f^{-1}(E)}.
\]
Indeed every neighbourhood of a point on the left maps onto a
neighbourhood meeting $E$, while the reverse inclusion follows by
continuity. Since characteristics agree at corresponding points, these
observations prove invariance of membership in $\overline{D(S)}$ under
pointed smooth equivalence.

For the next steps fix an algebraically closed field $K$ of
characteristic zero. Write $\mathcal H^K_{N,d}$ for the base change to $K$.

\begin{lemma}\label{lt:change}
For a finite algebra over $K$, membership of the corresponding
Hilbert point in the closure of the smooth locus is independent of
the generating tuple, including its length. A disjoint union of
embedded finite schemes with this property has the same property.
\end{lemma}

\begin{proof}
On $\mathcal H^K_{N,d}$ the tautological algebra is a locally free sheaf of
rank $d$. Adjoining an $M$-tuple of elements gives a vector bundle.
The assertion that this tuple generates is open, being witnessed
locally by a basis of $d$ monomials. The resulting open parametrizes
algebras with \emph{two} generating tuples. It has a second description
over $\mathcal H^K_{M,d}$ by exchanging the tuples. Indeed either tuple gives a
presentation by a polynomial ring, and any automorphism preserving the
tuple is the identity. The projections are smooth, so the assertion
follows by applying the smooth comparison twice.

For two embedded factors take the open in the product of their
Hilbert schemes where the supports are disjoint. Disjointness is
open because the intersection of the universal subschemes is finite
over the product. Union defines a morphism from this open to the
Hilbert scheme for the sum of the lengths. This morphism is \'etale.
To see the infinitesimal lifting property, take a family of unions
over a nilpotent thickening together with its prescribed splitting
on the closed subscheme. The idempotent of the first summand lifts
uniquely in the commutative finite locally free algebra, giving two
complementary locally free summands of the required ranks. This
construction glues by uniqueness. The resulting embedded factors
remain disjoint and recover the union. This proves formal \'etaleness,
and local finite presentation gives the claim.

The product of the smooth loci is smooth. Its closure contains all
pairs of $K$-points from their respective closures. For instance,
fixing a smooth $K$-point on one side gives the assertion first for
the other side by continuity, then one reverses sides. Here closed
$K$-points are dense in each smooth open. Restriction to the disjoint
open and the \'etale comparison prove the union statement. Iteration
handles any finite number of factors.
\end{proof}

We will also use the following simple device. Given a finite locally
free algebra on a parameter scheme, lift the chosen generators of a
specified fibre to local sections near the point. The determinant of
a monomial basis remains a unit on an open neighbourhood. There the
sections give a morphism to the original embedded Hilbert scheme.
Thus an abstract family specializing to the given algebra can be
used with the original embedding, after shrinking the parameter
scheme. In particular, if the parameter scheme is irreducible, a
dense open of fibres with the property in Lemma~\ref{lt:change}
suffices to prove it at the special point.

\subsection{Splitting off the excess linear generators}

Consider a local factor in degree three. In the notation of
Lemma~\ref{lt:table} change each lift $x\in X$ to
$x-\frac12 b(x,-)|_X$, using $U=X^\vee$. Products between the new
lifts of $X$ have no $z$ coefficient because $U^2=0$ and $b$ is
symmetric. Now change each $w\in W$ to $w-b(w,-)|_X$ so that its
products with the lifted $X$ vanish. These operations preserve the
cubic and do not affect the restriction of $b$ to $W$ since $WU=0$.
As $K$ is algebraically closed of characteristic zero we can
diagonalize and rescale on $W$, obtaining a basis $w_j$ with
$w_j^2=z$ and all products with other positive basis vectors zero.

Fix one such $w$. On a free $K[t]$-module with the original basis,
change only its square to
\[
                           w^2=z+t w .
\]
This defines a flat family of algebras. For associativity, products
of other positive basis vectors have no $w$ term, and both $z$ and
$w$ annihilate every other positive basis vector. For a nonzero
value of $t$ set
\[
                 e=t^{-1}w+t^{-2}z .
\]
Then $e^2=e$, $ew=te$ and $e$ kills the other positive basis elements.
Its summand is one-dimensional. The complement has basis $1-e$
together with the remaining positive vectors, since
$w=te-t^{-1}z$. The complement carries the same table with one $w$
deleted. By induction and Lemma~\ref{lt:change} the degree-three case
therefore reduces to $W=0$.

In degree two the same diagonalization gives the square $z$ for
each linear generator and zero mixed products. The same deformation
removes one generator at a time, eventually leaving the dual numbers
with basis $1,z$. In degree one the deformation $z^2=tz$ splits
them into two fields for $t\ne0$. A length-one Hilbert scheme is
affine space. This settles degrees zero through two.

\subsection{The balanced cubic case}

Suppose $W=0$, $s=3$ and put $r=\dim X$. After the preceding change
of lifts all products respect the grading with $X$ in degree one,
$U$ in degree two and $z$ in degree three. The Hilbert function is
$(1,r,r,1)$. Consider the parameter space
\[
 \mathcal T_r=
 \{T\in(\Sym^3 X)^\vee:
      \Sym^2 X\longrightarrow X^\vee\text{ is onto by }T\}.
\]
This is a nonempty open subset of affine space, hence irreducible.
The tables with $b=0$ form a free family there on a fixed basis.
All are generated by the same basis of $X$ by the rank condition.

In characteristic zero, identify $T$ with the polynomial
$f_T(v)=T(v,v,v)/6$ on $X$. The third derivatives give $T$.
The kernel of the presentation by $\Sym X$ is the apolar ideal of
$f_T$. Indeed a homogeneous differential operator of degree $i\le3$
annihilates $f_T$ exactly when following it by all operators of
degree $3-i$ gives zero. This is the kernel condition by the perfect
multiplication pairings in degrees $i,3-i$. For higher degrees both
ideals contain everything. Using divided-power contraction in place
of differentiation amounts to an invertible coordinate change on
the space of cubics, by the corresponding factorials.

We use the following results, with theorem numbers for the versions
listed in the references.
\begin{enumerate}
\item For $r\le5$ the length $2r+2$ is at most twelve. By Casnati,
Jelisiejew and Notari~\cite[Theorem A]{ltCJN} the Gorenstein locus in
the projective Hilbert scheme of this length is irreducible. Its
nonempty open of reduced configurations is dense. Restricting to
schemes supported in the affine chart shows that these algebras are
smoothable.
\item For $r=7$ we use Bertone, Cioffi and Roggero~\cite[Theorem
3.7]{ltBCR}, which gives smoothability for the local Gorenstein
Hilbert function $(1,7,7,1)$. The hypotheses on the field hold here.
\item For $r=6$ and for $r\ge8$, by Szafarczyk~\cite[Theorem 1]{ltSz},
the apolar ideal of a general cubic gives a smooth Hilbert point on
an elementary component.
\end{enumerate}
In the first two cases reduced configurations are smooth Hilbert
points by the disjoint union argument. In the last case the inverse
image of the closure of the smooth locus contains a dense open of
$\mathcal T_r$, so equals $\mathcal T_r$. Lemma~\ref{lt:change}
permits the original tuple in each case. This proves the assertion
over $K$.

\begin{proof}[Proof of Theorem~\ref{lt:closure}]
Over an arbitrary characteristic-zero field $k$ each $L_i/k$ is a
finite separable extension. Lifting a primitive element by its
simple minimal polynomial gives a coefficient section over $k$.
Hence, for an algebraic closure $\bar k$,
\[
 A_i\otimes_k\bar k =
   \prod_{\sigma:L_i\hookrightarrow\bar k\ {\rm over}\ k}
             A_i\otimes_{L_i,\sigma}\bar k .
\]
Each factor is local, since the extended maximal ideal is nilpotent
with residue field $\bar k$. The powers and the socle commute with
this scalar extension, the latter being the kernel of the joint
multiplication maps by a basis of the maximal ideal. Consequently
the factors are still short Gorenstein. The result over $\bar k$
applies to their disjoint union.

A smooth point after field extension maps to a smooth point before
extension, by faithfully flat descent of smoothness at a point for
field extensions. Continuity sends the closure into the closure of
the image. This proves the assertion over any characteristic-zero
base field, using $\bar k$ for the algebraic closure of the residue
field of the point. In particular take base field $\mathbb Q$. The
local criterion for smoothness identifies the smooth points of the
generic fibre with $D(\mathcal H_{N,d})$, since at such points the local base
ring is $\mathbb Q$ and flatness is automatic.

Finally, for positive residue characteristic apply
Theorem~\ref{lt:lift}. The image of the generic point of the trait
satisfies the characteristic-zero assertion. Indeed its algebra over
the fraction field is short Gorenstein, and one can apply the same
field-extension argument to its geometric point and project directly
to the generic fibre over $\mathbb Q$. The closed set
$\overline{D(\mathcal H_{N,d})}$ therefore contains its specialization $x$.
\end{proof}

\begin{corollary}\label{lt:exclude}
The full Hilbert schemes at short Gorenstein algebras, even with
arbitrary lengths, numbers of generators and numbers of supports,
omit the following smooth equivalence classes over $\ZZ$.
\begin{enumerate}
\item $\Spec\mathbb F_p$ for each prime $p$,
\item $\Spec\ZZ[t]/(t^e-p)$ at $(p,t)$ for $e\ge2$,
\item $\Spec\ZZ[t]/(t^2)$ at the prime $(t)$.
\end{enumerate}
Over every characteristic-zero field the double point is likewise
excluded for smooth equivalence over that field.
\end{corollary}

\begin{proof}
The first two exclusions follow from Lemma~\ref{lt:arith}. The
scheme in the third has no smooth points in characteristic zero,
as its generic fibre is a nonreduced point. Hence its indicated
point cannot satisfy the invariant of Theorem~\ref{lt:closure}.
The same argument applies to the double point over a field.
\end{proof}

To clarify the geometric scope, suppose instead that the hypothesis
is imposed on the algebra over an algebraic closure. Each maximal
ideal of an original local factor extends to a nilpotent ideal,
hence lies after extension in the product of the geometric radicals.
Its fourth power is zero by faithful flatness. For the Gorenstein
condition, the finite dual $\Hom_k(A,k)$ becomes the dual over the
extended field. It is then locally free of rank one over the extended
algebra, so descends to a locally free module of rank one over $A$.
For a local factor this is equivalent to being Gorenstein. Indeed
the socle of its dual is the dual of its residue field, which has
dimension one over that residue field. Conversely a functional
nonzero on the socle of a local Gorenstein algebra gives a perfect
multiplication pairing, since every nonzero ideal contains the
socle. Thus the same exclusions hold for the geometric condition,
in particular for graded local Gorenstein points of socle degree
at most three.

The arithmetic and characteristic-zero arguments are logically
separate. Unramified lifting rules out even the reduced flat examples
$S_e$ with smooth generic fibre. The specialization theorem rules out
a nilpotent singularity over $\mathbb Q$ where no test in positive
residue characteristic is available.

\section{The sharp threshold and its numerical form}\label{sec:sharp}

\begin{proof}[Proof of Theorems~\ref{th:cat} and \ref{th:main}]
Start with a representative of the desired type. Proposition~\ref{source:inc} gives the incidence point of that type. Theorem~\ref{ct:tests} permits the choice of $C$ in the residue characteristic of this very point. It can be chosen over the prime field. Apply \eqref{eq:quartic}. Proposition~\ref{prop:shape} gives the middle rank and concision, and Theorem~\ref{mx:quartic} compares the entire rank locus with the incidence. This proves Theorem~\ref{th:cat}.

Theorem~\ref{neg:main} now supplies exactly the hypothesis of Theorem~\ref{th:full}. The functional at the marked filtered quotient is zero below degree four. Its point in the open of lists maps both to the quartic and to the filtered quotient. Translation by zero gives the specified point in the full Hilbert scheme. The composite of the comparisons gives the desired equivalence. If the data have been written over a larger field than the residue field of this Hilbert point, homogeneity descends by the vanishing of the nonzero weight entries in the table. The quotient is then standard graded, and the Hilbert function and perfect complementary pairings can be tested after extending the field. Its maximal ideal is the positive part. The absence of a linear annihilator proves the embedding dimension assertion.

For the numerical claim, keep the surface and the line bundle $L_*$ of Section~\ref{source:section} fixed. Write $P(c)=ac^2+dc+e$ for its Hilbert polynomial, with $a>0$. For all sufficiently large $c$ the construction gives
\begin{align*}
 N&=6P(c)+P(3c)=15ac^2+9dc+7e,\\
 b&=12P(2c)=48ac^2+24dc+12e,\\
 \ell&=2+2N+b=78ac^2+42dc+26e+2 .
\end{align*}
Thus $b/N\to16/5$ and $\ell/N\to26/5$. Every member of the sequence realizes the same prescribed type. Finally Corollary~\ref{lt:exclude} excludes both of the types asserted below the threshold. Already the first exclusion suffices for optimality over $\ZZ$.
\end{proof}

\subsection{Thickness and lifting length}

The same sequence can be chosen for each of the types excluded by the short-algebra argument. We give three consequences which distinguish features of singularities not measured by tangent dimension.

\begin{corollary}\label{cor:height}
Fix a prime $p$ and an integer $h\ge1$. At some graded local Gorenstein points of socle degree four the local ring of the full Hilbert scheme satisfies
\[
                     p^h=0,\qquad p^{h-1}\ne0.
\]
The embedded point lifts over $W(\Omega)/p^h$ for a suitable algebraically closed extension $\Omega$ of its residue field. There is no lift over a local ring with $p^h\ne0$. The same assertions hold for the corresponding rank scheme.
\end{corollary}
\begin{proof}
Use the type of $\Spec\ZZ/(p^h)$. A smooth pointed morphism gives a faithfully flat local homomorphism. Vanishing and nonvanishing of each specified integer therefore propagate in both directions. Existence of a lift over truncated Witt vectors, allowing extension of the residue field, is invariant by the argument of Lemma~\ref{lt:arith}, stopping after $h$ steps. It holds for the starting point by the structure map. Any lift to a local ring inducing the given point on its closed fiber would receive a map from the local ring, hence would kill $p^h$.
\end{proof}

A different example is the type at $(p,t)$ of $\Spec\ZZ[t]/(t^e-p)$ for $e>1$. Its local ring is flat over $\ZZ$ and regular, yet it has no unramified lift. Indeed its maximal ideal is generated by $t$ and its dimension is one. Regularity and flatness over $\ZZ$ ascend and descend through the smooth local maps, by the flat local criterion with regular fibers and faithfully flat descent \cite{stacks}. Theorem~\ref{th:main} therefore gives regular Hilbert local rings at quartic points with this failure of lifting. In particular, failure of the lifting test need not arise from nilpotence of $p$.

For a characteristic-zero example, take the prime $(t)$ in $\ZZ[t]/(t^h)$, $h\ge2$. The nilradical in the local ring has exact nilpotence index $h$. This index is preserved under a smooth local map $A\to B$ of Noetherian rings. Indeed $B/\sqrt{0_A}B$ is reduced by smoothness over a reduced base, while $\sqrt{0_A}B$ is nilpotent. Faithful flatness detects the last nonzero power. Thus there are quartic points on the generic fiber with every such index. One may also see this thickness generically along a component. The source ring has a single minimal prime and its reduction is regular. Regularity of the reduction passes across the same comparisons. Moreover each successive quotient of powers of the nilradical, through exponent $h-1$, is free of rank one over the reduction in this example. These quotients commute with smooth local base change by flatness and the formula for the nilradical. Freeness of rank one descends by faithful flatness. At the resulting Hilbert point the reduced local ring is therefore a domain and all these quotients remain nonzero on localization at its generic point. Corollary~\ref{cor:local} locates this component among those with general member supported at one point. This argument concerns generic thickness of a component of the full Hilbert scheme, as distinct from nilpotents on a chosen closed section.

\section{Many algebras with one associated graded algebra}\label{sec:tails}

The full comparison has a consequence for the isomorphism problem. Consider a point on the quartic rank scheme constructed from a surface. Lower coefficients of a perfect functional are free. Some of this freedom amounts to changing the perfect functional on one algebra, and some amounts to changing the generators. How much remains after both changes?

We answer this first at the level of the cubic coefficient. This is a concrete use of the action on dual generators studied in \cite{localAG}. For related results on the associated graded algebra and canonical grading see \cite{im,er4}. We include the details of the action since we also need its behavior in characteristics two and three.

\subsection{The family and its Hilbert points}

Keep $F$ fixed over a field $k$, set $E$ equal to its space of linear arguments, and use the notation $T_i=\Sym^i E$. Throughout this section suppose $F$ is concise, of middle rank $b$, with the translation hypothesis of Theorem~\ref{th:full}. Let
\[
  \Phi=F+G+Q+L+c,\qquad
  (G,Q,L,c)\in T_3^*\oplus T_2^*\oplus E^*\oplus k .
\]
We regard $\Phi$ as a functional on the truncated polynomial ring $T_{\le4}=T/(E)^5$, and set $A_\Phi=T_{\le4}/\Ann(\Phi)$. Here annihilation always means annihilation after arbitrary multiplication. Write $A_F=T/\Ann(F)$ for the graded algebra. We remember the map $E\to\mathfrak m/\mathfrak m^2$ as a marking when specified.

\begin{proposition}\label{prop:alltails}
For every choice of lower coefficients the associated graded algebra of $A_\Phi$ is canonically identified in the given coordinates with $A_F$. The points of the full Hilbert scheme determined by these quotients have the same type as the point of $F$ on the rank scheme. This holds also for choices over extension fields, with type taken at the image point.
\end{proposition}
\begin{proof}
The pivot conditions of Lemma~\ref{lem:middle} depend only on $F$. Its reduction of each additional monomial in its own degree uses only the complementary pairing of $F$. In degree two this is the correction by $P$, in degree three it uses pairing with the variables, and in degree four it uses pairing with $1$. Thus the associated graded quotient has precisely the stated multiplication. Equivalently an initial relation of order $i$ kills $F$ against degree $4-i$, and equality follows from the Hilbert function.

The translation chart of Lemma~\ref{lem:trans} is \'etale on a neighborhood of the homogeneous point. We check that translation from $\Aff^N\times\mathcal P$ is \'etale at $(0,[A_\Phi])$ for every list. On tables, the action
\[
              a_{uv}^w\longmapsto t^{\deg w-\deg u-\deg v}a_{uv}^w
              \quad(t\ne0)
\]
comes from replacing the variable generators by their multiples by $t^{-1}$ and taking their induced monomial basis. It preserves $\mathcal P$. On $\mathcal P$ this extends to $t=0$ with value the associated graded table. The translation map is equivariant when the translation vector is scaled by $t^{-1}$ as well. This equivariance is an identity over $\mathbb G_m$ over $\ZZ$. After adjoining the invertible parameter on source and target, the universal scalings give isomorphisms, so the \'etale locus is invariant by smooth base change and descent. The preimage of the \'etale locus along the scaling curve through $(0,[A_\Phi])$ is open containing zero. It contains a nonzero geometric parameter. Equivariance carries the assertion back to $t=1$, since scaling there and at any nonzero parameter acts by isomorphisms. One may check this after extension to a large field by testing membership of the image point in the original open locus. This proves the claim for the full Hilbert scheme by the two smooth projections of Theorem~\ref{th:full}.
\end{proof}

\subsection{Which cubic coefficients survive?}

Define a subspace $U_F\subset T_3^*$ by the images of the following two linear maps. For $h:E\to T_2$ and $a\in E$ set
\begin{align*}
 D_F(h)(x,y,z)&=F(h(x)yz+xh(y)z+xyh(z)),\\
 C_F(a)(x,y,z)&=F(axyz),\\
 U_F&=\im D_F+\im C_F,\qquad M_F=T_3^*/U_F .
\end{align*}
The first map factors through $\Hom(E,(A_F)_2)$, so that
\begin{equation}\label{eq:tailcount}
 \dim M_F\ \ge\ \binom{N+2}{3}-Nb-N .
\end{equation}
The second summand handles changes of the perfect functional. In characteristic different from three it is redundant, since $D_F(x\mapsto ax)=3 C_F(a)$. Keeping it makes the assertion uniform.

\begin{theorem}\label{th:mark}
A marked isomorphism $A_\Phi\simeq A_{\Phi'}$, acting identically on $E$ modulo the square of the maximal ideal, implies $[G]=[G']$ in $M_F$. In characteristic different from two this condition is sufficient. In every characteristic, each unmarked isomorphism class in this family maps into a single orbit on $M_F$ of the linear stabilizer of the line $kF$, with the action normalized to fix $F$.
\end{theorem}
\begin{proof}
An isomorphism lifts to an automorphism of $T_{\le4}$ by lifting the images of the generators to elements with zero constant term. The resulting substitution is invertible on the associated graded ring because its linear term is invertible. The finite filtration then gives invertibility. After this substitution the two dual generators with equal annihilator differ by multiplication by a unit, acting on functionals by
\[
                           (u\Phi)(f)=\Phi(uf).
\]
Indeed on the common quotient the two perfect pairings identify the dual with a free module of rank one over the quotient. Both functionals generate it. Lift the relating unit to the truncated polynomial ring, which is local with the same residue field. Conversely both operations preserve the isomorphism class, and a substitution with identity linear part preserves the marking.

For identity linear part the scalar term of the unit must be one since the leading forms agree. On cubic inputs only the quadratic part $h$ of the substitution and the linear part $a$ of the unit can affect the result. Expanding three factors shows that the difference is exactly $D_F(h)+C_F(a)$. Every such change is possible, at the cost of possibly changing lower coefficients. An arbitrary linear part $g$ must preserve the line $kF$ by comparing the leading coefficients. If $F\circ\Sym^4g=\alpha F$, the linear change acts by $G\mapsto\alpha^{-1}G\circ\Sym^3g$. Conjugating substitutions and changing $a$ show that $U_F$ is stable. This proves both necessary assertions.

Suppose the cubic classes agree. First match the cubics by the indicated changes. To adjust the quadratic coefficient, use $x\mapsto x+h_3(x)$ with $h_3:E\to T_3$. The change on two inputs is
\[
                    F(h_3(x)y)+F(xh_3(y)).
\]
The map $T_3\to E^*$ is onto by concision. Thus we can produce the sum of any bilinear form and its transpose. When $2$ is invertible this gives every symmetric bilinear form. Next a substitution $x\mapsto x+h_4(x)$ changes the linear functional by $F(h_4(x))$, which is arbitrary. Finally a unit $1+u_4$ adjusts the constant by $F(u_4)$. Each step fixes the coefficients of larger degree. This proves sufficiency.
\end{proof}

\begin{corollary}\label{cor:moduli}
For the sequence in Theorem~\ref{th:main}, over an algebraically closed extension field, the family with the same associated graded algebra contains infinitely many pairwise nonisomorphic algebras for all sufficiently large $N$. More precisely, a family of isomorphism classes covering a dense open of $M_F$ by linear stabilizer orbits requires at least
\[
                    \binom{N+2}{3}-Nb-N-N^2
\]
parameters if representatives vary algebraically over schemes of finite type over that field. Each of the corresponding embedded points has the prescribed type.
\end{corollary}
\begin{proof}
Take a linear section of the surjection onto $M_F$ and set the terms below the cubic equal to zero. This gives a family by the pivot calculation. The stabilizer is an algebraic subgroup of $\GL(E)$ and has dimension at most $N^2$. If representatives in $M_F$ vary by a morphism from a scheme of dimension $d$, their translates have closure of dimension at most $d+N^2$ by applying the dimension bound for images to the product with the group. This also works for finitely many families using the maximum dimension. Use \eqref{eq:tailcount} and $b/N\to16/5$. The lower bound has leading term $N^3/6$. In particular no finite union of orbits covers $M_F$ for large $N$. Proposition~\ref{prop:alltails} gives the final assertion.
\end{proof}

\subsection{A quadratic invariant in characteristic two}

There is a specific failure of the sufficiency direction in Theorem~\ref{th:mark} when $2=0$. We can describe it exactly on the subfamily $G=0$ of our surface examples. The quadratic coefficient $Q$ here is a functional on $T_2$, so $Q(y^2)$ is a diagonal value of a symmetric bilinear form.

\begin{proposition}\label{prop:two}
Over an algebraically closed field of characteristic two let $F$ be the quartic of \eqref{eq:quartic}. For $G=0$, the marked isomorphism class of $A_\Phi$ is determined exactly by the additive function
\[
                       Y\longrightarrow k,\qquad y\longmapsto Q(y^2).
\]
Every additive function satisfying $q(ty)=t^2q(y)$ occurs. In particular these examples include algebras not isomorphic even without a marking to their associated graded algebra although the cubic term is zero.
\end{proposition}
\begin{proof}
In the graded algebra the kernel of the square map from degree one to degree two is exactly $Y$. Indeed mixed terms disappear when squaring. On $W$ the square of $\sum a_i\otimes e_i$ has image $\sum a_i^2\otimes e_i^*$ in $R_2\otimes D^*$ under the factorization of Proposition~\ref{prop:shape}. The domain property of $R$ detects each $a_i$. Moreover squares of basis vectors of $W$ have linearly independent images. A relation would be the square of a linear combination since the field is perfect.

For any lift of $y$ in the maximal ideal of $A_\Phi$, the square belongs to the socle. To verify this first use the named linear lift. Its square pairs with every linear argument by $G=0$, and with every quadratic by $F(Y^2 T_2)=0$. The square thus annihilates the maximal ideal by the perfect functional. Its value under that functional is $Q(y^2)$. A different lift changes the square by the square of an element of $\mathfrak m^2$. Such squares vanish, since in degree four the square of every quadratic monomial has even $Y$-degree, while $F$ has $Y$-degree one. The normalized identification of the socle with $k$ is the one given by $F$ on products of four linear elements. It is preserved by a marked isomorphism. This proves necessity. Vanishing of the whole function is intrinsic even without a marking, since the domain is characterized by the square map in the associated graded algebra.

Conversely suppose the functions agree. Multiplication of the dual generator by $1+u_2$, $u_2\in T_2$, changes the quadratic coefficient by $F(u_2\,{-})$ and preserves $F$ and the zero cubic. The independence of the squares from $W$ in $(A_F)_2$ and the perfect middle pairing let us match all diagonal entries on a basis of $W$ this way. The entries on $Y$ are unchanged. The remaining discrepancy is symmetric with zero diagonal. It is the sum of a strictly upper triangular matrix and its transpose. The cubic substitution in the proof of Theorem~\ref{th:mark} therefore corrects it, and the linear and constant terms can be matched as before. Finally one prescribes an arbitrary such function by prescribing the diagonal values on a basis of $Y$. Any nonzero one distinguishes the resulting algebra from $A_F$.
\end{proof}

\section{What the threshold measures}

There are three different degrees in the argument. The first is the degree of a relation in an embedded surface ideal. The incidence of degrees two and three works because higher relations lift through a linear presentation. The second is the degree of a dual generator. Here the two pairs in a quartic can be tested against each other, allowing those incidence equations to survive changes of coordinates. The third is the degree at which we must test the square of the annihilator. Degrees five and six control the passage from a graded rank condition to the full Hilbert scheme. A proof only in degree four would have no control over that last comparison.

Our minimality assertion concerns the second of these degrees. There is a separate optimality inside the construction. Proposition~\ref{ct:minimal} shows why six colors are needed for the stated ordered identity with uniqueness. It gives no lower bound of six on the size of an auxiliary space in other constructions. Likewise $26/5$ is an achieved limiting ratio of length to embedding dimension. A smaller ratio would require either a change in the ranks contributed by surface multiplication or a different realization.

The arithmetic and geometric obstructions below four also behave differently under a change of base. The impossibility of lifting the type of $\Spec\mathbb F_p$ disappears if all comparisons are performed only over $\mathbb F_p$. The double point obstruction in characteristic zero survives comparisons made over a characteristic-zero field. It would be useful to determine, for each fixed positive characteristic, which types occur in the corresponding Hilbert schemes considered solely over that field. The sharp statement proved here uses the arithmetic base throughout.

\paragraph{Computational and writing disclosure.}
The finite calculation concerns the four explicit integer matrices in Section~\ref{ct:section}. Their construction, minor selection and exact verification are specified there. AI tools assisted with the mathematics, literature review, drafting and informal checks. The text was primarily AI-generated. No formal proof verification is claimed.

\appendix
\section{Reproducing the certificate}\label{app:verify}

The following is executable Python 3.8 or later, using only the standard library. Run with assertions enabled. The block can be copied directly from the source. It checks all twelve pivot counts and prints the rows of Table~\ref{ct:table}. This implementation selects independent rows in order, which is equivalent to selecting pivot columns of the transpose. The dictionary \texttt{base} indexed by leading positions stores normalized rows over the auxiliary field. An index is accepted precisely when its row increases the span of the prefix.

For the integer determinants we use fraction-free elimination \cite{bare}. To see the recurrence, after $j$ pivots each trailing entry is the determinant of the leading $j$ rows and columns bordered by its own row and column, in the current row order. For $j=0$ this is the original entry. The determinant identity on two bordering rows and columns multiplies the next bordered determinant by the leading $j$-minor, giving the difference of products used below. This follows also by taking the two by two Schur complement over the rationals. Row exchanges occur only among rows still to be processed. Hence the division by the previous pivot is exact, and the last entry has the desired absolute value. No floating point arithmetic enters the test.

{\small
\begin{verbatim}
from itertools import combinations as choose
from itertools import combinations_with_replacement as multisets
from math import gcd

D = range(6)
pairs = list(choose(D, 2))
triples = list(choose(D, 3))

def matrices(s):
    c = {u: (17*s + 31*h + s*h*h + s**(2 + h%5)) % 11 - 5
         for h, u in enumerate(triples)}

    def C(i, j, k):
        return c.get(tuple(sorted((i,j,k))), int(i == j == k))

    A = []
    for i,j,k in triples:
        for t in D:
            row = [0]*90
            for x,y,z,a in [(i,j,k,1),(j,k,i,1),(i,k,j,-1)]:
                for l in D:
                    row[6*pairs.index((x,y))+l] = a*C(l,z,t)
            A.append(row)
    yield A

    K = [[((i,j),1)] + [((l,l),-C(i,j,l)) for l in D]
         for i,j in pairs]
    B = [[(x+y,a*b) for x,a in u for y,b in v]
         for u,v in multisets(K,2)]

    def times_D(L):
        return [[(x+(i,),a) for x,a in u] for u in L for i in D]

    def rows(d,L):
        ids = {m:j for j,m in enumerate(multisets(D,d))}
        out = []
        for u in L:
            r = [0]*len(ids)
            for x,a in u:
                r[ids[tuple(sorted(x))]] += a
            out.append(r)
        return out

    yield rows(3,times_D(K))
    yield rows(4,B)
    yield rows(5,times_D(B))

def indices(A,p):
    base, found = {}, []
    for i,row in enumerate(A):
        v = [a%p for a in row]
        for j in range(len(v)):
            z = v[j]
            if not z:
                continue
            if j not in base:
                base[j] = [a*pow(z,-1,p)%p for a in v]
                found.append(i)
                break
            v = [(a-z*b)%p for a,b in zip(v,base[j])]
    return found

def det(A):
    n, prev = len(A), 1
    for j in range(n-1):
        h = next(i for i in range(j,n) if A[i][j])
        A[j],A[h] = A[h],A[j]
        for i in range(j+1,n):
            for k in range(j+1,n):
                z = A[j][j]*A[i][k] - A[i][j]*A[j][k]
                A[i][k], rem = divmod(z,prev)
                assert rem == 0
        prev = A[j][j]
    return abs(A[-1][-1])

g = 0
for s,p in [(1,3),(1,5),(2,2)]:
    v, check = 1, []
    for A,r in zip(matrices(s),(84,55,120,252)):
        I,J = indices(A,p), indices(zip(*A),p)
        assert len(I) == len(J) == r
        d = det([[A[i][j] for j in J] for i in I])
        check.append(d % 1000003)
        v *= d
    assert v % p
    g = gcd(g,v)
    print(s,p,check,len(str(v)),g.bit_length())
assert g == 1
\end{verbatim}
}
\begingroup\small\raggedright\endgroup
\end{document}